\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Horizontal deformation rings at CM points}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Horizontal Deformation Rings and Tame Resonance at CM Points of Hida Families},
  pdfkeywords={Hida families, CM points, ordinary deformation rings, level raising, congruence ideals, tame resonance},
  pdfsubject={Ordinary deformation theory and horizontal level raising}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\usepackage{listings}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Ocal}{\mathcal O}

\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\Sel}{\operatorname{Sel}}

\newcommand{\Gal}{\operatorname{Gal}}

\allowdisplaybreaks[2]
\begin{document}
\title{Horizontal Deformation Rings and Tame Resonance at CM Points of Hida Families}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
At a nonclassical CM point where tame level raising occurs, we identify the full horizontal ordinary deformation ring with the completed refined Hecke algebra. For an explicit family at $p=7$ of tame level $333$, the ring is $E[[H,T]]/(HT)$, including on nonreduced Artinian coefficients. Its unique new branch is regular, meets the CM branch in length one and has even weight ramification. A criterion in terms of seventh powers in finite fields gives ramification index two at both crossings for each of six explicit primes. We determine the restriction-trace algebra, reducibility and congruence ideals, relative adjoint modules and discriminants. We classify the primes giving crossings in $7\Z_7$. They have natural density $7/96$, and their two weights, counted equally, are Haar equidistributed. The subset of admissible primes has density $1/28$. We give a classical proof of the bound of two primes per weight and present the global equations for arbitrary finite tame sets. Separately, using the $7$-adic Schanuel statement of a recent preprint, we deduce uniqueness of the prime and algebraic independence of weights selected at distinct primes.
\end{abstract}


\begingroup\small\setlength{\parskip}{0pt}\tableofcontents\endgroup\clearpage

\section{Introduction}\label{sec:intro-new}
The intersection of old and new components in a $p$-adic family of modular forms poses two distinct questions. The first is whether a prescribed point of an old component also belongs to a new component. The second asks for the complete local deformation ring at that point, rather than just its reduced automorphic locus. Even if the level-raising equation has a simple zero in weight space, the new component need not be unramified over weight. In particular the length of an old/new intersection and the order of an eigencharacter congruence ideal after extension of weight coefficients are different invariants.

This article addresses both questions, with emphasis on the full deformation ring at nonclassical CM points of an explicit ordinary family. We work at $p=7$ with $D=\Q(\sqrt{-3})$ and the weight-four CM theta series of tame level $9$, with its inducing Hecke character twisted by a quadratic character of $G_D$ (not a Dirichlet twist over $\Q$). The resulting family has tame level $N_0=333$, nebentype $\xi=\eta_{37}$ and coefficient ring $I_0=\Z_7[[W]]$, with $W=0$ at weight four. It is ordinary and residually distinguished. The two residual adjoint class-group tests needed below are small enough to evaluate by exact integer arithmetic. This gives a rigid minimal deformation problem before any new tame prime is allowed.

\subsection*{Main results}
For a rational prime $q\notin\{3,7,37\}$, a weight $w\in7\Z_7$ is called \emph{resonant for $q$} if the Frobenius eigenvalues of the CM representation $V_0=T_w[1/7]$ have ratio $q^{\pm1}$. The ordinary deformation problem considered below has prescribed weight determinant, distinguished ordinary line and unramified quotient at seven, fixed finite inertia types at $3,37$, and unrestricted ramification at a specified finite set of additional tame primes. Let $E/\Q_7$ be a finite coefficient extension and $x=W-w$. Throughout, completions at such weights are of characteristic zero.

\Needspace{14\baselineskip}\begin{mainthm}[Horizontal $R=T$; Theorems~\ref{thm:73-crossing-node} and~\ref{thm:73-horizontal-RT}]\label{main:node}
Let $q$ be any resonant prime at $w\in7\Z_7$, and allow only $q$ as an additional ramified prime. Order the Frobenius eigenvalues as $q\lambda,\lambda$ and choose the refinement $U_q=\lambda$. The full ordinary Hecke algebra $A_q$ completed at this point, with fixed tame character and including both $q$-old and $q$-new forms, satisfies
\[
 R_q^{\mathrm{ord,hor}}\simeq A_q\simeq E[[H,T]]/(HT).
\]
The isomorphism represents the full ordinary deformation functor, without imposing a Steinberg equation at $q$ in advance. If $F$ is an arithmetic Frobenius lift, $\sigma$ a tame pro-seven inertia generator and $c$ a complex conjugation, one may take
\begin{align*}
 H&=\operatorname{tr}(\rho(F))^2-\frac{(q+1)^2}{q}\det\rho(F),\\
 T&=\operatorname{tr}((\rho(\sigma)-1)\rho(c)).
\end{align*}
The CM branch is $T=0$, the unique regular new branch is $H=0$, and
\[
 x=f(H)+\phi(T),\qquad f'(0)\ne0,\qquad 0\ne\phi(T)\in T^2E[[T^2]].
\]
The intersection has length one and the new branch has finite positive even weight ramification index $e_q=\operatorname{ord}_T\phi$ (with the chosen weight $w$ suppressed in the notation). We have $e_q=2$ at both weights for each of the primes \[24571,\quad62539,\quad63421,\quad72661,\quad74551,\quad132049\] by Theorem~\ref{thm:explicit-two} and Corollary~\ref{cor:six-primes}.
\end{mainthm}

Diamond's divisor theorem realizes every resonance by an ordinary $q$-new branch at the prescribed weight. To construct explicit crossings, take split primes $q\equiv1\pmod{21}$ with $\xi(q)=1$ and $d_q\in\Z_7^\times$, where, for a generator $\alpha$ of a prime of $D$ above $q$,
\[
 d_q=\frac{\log_7\langle\alpha/\alpha^c\rangle}{\log_7 8},
 \qquad w_{q,\pm}=8^{-3}\exp(\pm\log_7(q)/d_q)-1.
\]
There are infinitely many such primes, including $127$, $337$ and $113779$. The existence theorem (Theorem~\ref{thm:73-horizontal-crossing}) needs neither these congruence conditions nor the unit-slope hypothesis.

\begin{mainthm}[Distribution of resonances, Theorem~\ref{thm:density}]\label{main:resonance}
The rational primes having a resonance in $7\Z_7$ have natural density $7/96$. Each contributes two distinct weights. Counting both signs equally gives equidistribution for normalized Haar measure on $7\Z_7$. The same distribution holds for the admissible subset, of density $1/28$.
\end{mainthm}

At a fixed weight the classical splitting bound of Emsalem gives at most two primes. We include the direct argument using Serre's formulation of six exponentials \cite{Serre66}. Section~\ref{sec:double-resonance} treats a stronger input separately. With the $7$-adic Schanuel statement in \cite{Padic}, each weight admits at most one prime, and picking one weight for each of finitely many distinct resonant primes gives algebraically independent numbers over $\Q$. The node, the explicit ramification calculation and the density theorem are independent of that input.

\begin{mainthm}[Global presentation; Theorem~\ref{thm:73-multi-equations}]\label{main:global}
Let $Q$ be any finite set of additional tame primes and let $q_1,\ldots,q_r$ be its resonant primes. The relaxed ordinary deformation functor on local Artinian $E$-algebras with residue field $E$ is represented by
\[
 R_Q\simeq\frac{E[[x,T_1,\ldots,T_r]]}
 {(T_i(x-\phi_i(T_1,\ldots,T_r)):1\le i\le r)},\qquad r\le2,
\]
where each $\phi_i$ has zero constant and linear terms and is invariant under simultaneous sign reversal. The invariant $T_i$ vanishes exactly when the deformation is unramified at $q_i$; every nonresonant extra prime is automatically unramified.
\end{mainthm}
The proof uses Poitou--Tate duality and a small-extension argument which excludes additional global relations, including mixed relations invisible on the individual one-prime slices. For a single resonance it gives a node even without an automorphy input; finiteness of the weight map on its second branch is a separate assertion.

\subsection*{Congruence, ramification and restriction traces}
Several distinct invariants of the single-prime node are determined. On its new branch $\mathscr B=E[[T]]$, the branch congruence ideal, defined by the annihilator of the kernel of the projection onto that branch, is $\mathfrak c_{\rm br}=(T)$. The trace reducibility ideal on restriction to $G_D$ is $(T^2)$ and the weight ideal is $(T^{e_q})$. With weight algebra $\mathscr C=E[[x]]$, the congruence ideals of the eigencharacters on the full and new-only algebras after scalar extension to $\mathscr B$ are respectively $\mathfrak c_{\rm eig}=(T^{e_q})$ and $\mathfrak c_{\rm eig,new}=(T^{e_q-1})$. In particular $\mathfrak c_{\rm eig}=\mathfrak c_{\rm br}\mathfrak c_{\rm eig,new}$ (Corollary~\ref{cor:73-eigencongruence}). The full fixed-weight deformation ring is $E[[T]]/(T^{e_q+1})$; the special fixed-weight fiber is $E[[T]]/(T^{e_q})$. Writing $Z=T^2$, the closed algebra generated by the restricted traces is $E[[H,Z]]/(HZ)$, and the restriction-trace new branch has weight ramification $e_q/2$. In particular, a reducible trace need not come from a representation admitting a stable direct summand over the same nonreduced ring.

The relative fixed-weight adjoint modules on the new branch are $\mathscr B/(T^{e_q})$ and $\mathscr B/(T^{e_q-1})$, for the full and special deformation conditions respectively. Their Fitting ideals are respectively $\mathfrak c_{\rm eig}$ and $\mathfrak c_{\rm eig,new}$ and differ by $\mathfrak c_{\rm br}$. The corresponding discriminant orders over weight are $e_q+1$ for the full node and $e_q-1$ for the new branch. Theorem~\ref{thm:73-cubic-obstruction} detects $e_q=2$ by a second-order Frobenius trace. We evaluate its reduction using reciprocity in three quadratic fields. The calculation controls a possible denominator in the second-order cochain, so it does not require an integral second-order lift.

\subsection*{Relation to prior work}
The existence of old/new intersections is part of established level-raising theory: Diamond \cite[Theorems~6A--6C]{Diamond89}, Emerton--Pollack--Weston \cite{EPW06}, Paulin \cite{PaulinGeomLR}, and Newton \cite{NewtonCompletedLR,Newton16}. In particular Newton \cite[Proposition~4.9]{Newton16} exhibits a characteristic-zero crossing at $13$ in a Hida family via a quaternionic eigenvariety. Here we specify both weights for a positive-density set of primes and compute the completed algebra at the selected refinement. We use Diamond's horizontal divisor statement, not a new level-raising theorem. Betina--Dimitrov \cite{BetinaDimitrov21} determine local geometry at $p$-irregular weight-one CM points and use Roy's strong six-exponentials theorem for anticyclotomic $\mathcal L$-invariants. Here the refinement is $p$-distinguished, the base point is nonclassical, and the new tangent comes from tame inertia; the six-exponentials argument bounds the number of distinct resonant primes at one weight. For weight ramification and congruence invariants see also Betina \cite{BetinaRM} and Kramer-Miller \cite{KramerMiller22}.

There is a particularly close structural precedent: Hida \cite{HidaAnticyc} and his appendix to Castella--Wang-Erickson \cite[Theorem~A.2.1]{CastellaWE22} obtain presentations of the form $\Lambda[[T]]/(T S_+)$, with $S_+$ even in $T$, and an invariant subring in $T^2$. Their hypotheses and minimal deformation setting differ from ours (in particular their inducing residual ratio is assumed to have order at least three, whereas ours is quadratic). The self-twist, parity and double-cover mechanism are therefore not claimed as new. For minimal dihedral deformation criteria see Deo--Wiese \cite{DeoWiese20}. The tame monodromy equation belongs to the local deformation theory of Paulin and Shotton \cite{PaulinGeomLR,Shotton16,Shotton22}; the principle that local relations suffice when global obstructions vanish is due to B\"ockle \cite[Theorems~3.1 and~5.2]{Boeckle07}. The theory of trace reducibility ideals and the interpretation of relative cotangents by adjoint cohomology likewise have established foundations in Bella\"iche--Chenevier \cite[Section~1.5]{BellaicheChenevier09} and Mazur--Tilouine \cite[Proposition~25]{MazurTilouine90}.

Nonminimal ordinary $R=T$ is also established in the residual setting under suitable hypotheses. In particular, Emerton--Pollack--Weston \cite[end of Section~2.6, arXiv version]{EPW06}, using Wiles, Taylor--Wiles and Diamond \cite{Diamond96}, identify their universal ordinary algebra $\mathbb T_\Sigma$ with a deformation ring allowing additional tame ramification. Our residual representation satisfies their stated irreducibility condition on restriction to $G_{\Q(\sqrt{-7})}$ (Section~\ref{sec:73-separated}). Thus we do not claim a new general modularity lifting theorem, or a new principle of nonminimal $R=T$. Their algebra is defined using operators away from the auxiliary tame level; a comparison with the full fixed-character algebra, with the selected $U_q$ refinement, must specify the horizontal local factors and coefficient functors. We give a direct characteristic-zero comparison at the specified points. For congruence ideals we also use the distinction between a branch projection and the eigencharacter after extension of weight coefficients; compare Maksoud \cite[Proposition~9 and Appendix~A]{Maksoud26} for the latter convention.

The classical bound of two is an instance of Emsalem's splitting theorem \cite{Emsalem}, as explained in Section~\ref{sec:73-fixed-crossings}. Our arithmetic results describe which primes occur, their density and the distribution of the corresponding points. The deformation calculation identifies the precise trace and inertia coordinates of the completed ordinary algebra. In the quadratic ramification example, we need a second-order calculation in addition to the local equations. The restriction-trace, adjoint and discriminant formulas are applications of this presentation.

The comparison proceeds in two steps. Minimal rigidity and duality give a presentation of the Galois deformation ring. The map to the new Hecke quotient then factors through $R_q^{\mathrm{ord,hor}}/(H)=E[[T]]$. We prove surjectivity on cotangent spaces, and level raising provides the dimension needed for injectivity. Gluing the old and new quotients identifies the natural comparison map itself. In particular the global presentation does not assume the existence of a new automorphic branch. The horizontal results do not assert an integral nonminimal $R=T$ theorem at the residual characteristic-seven point.

\section{The CM family and minimal ordinary rigidity}\label{sec:minimal}
\subsection{The explicit CM seed and local types}\label{sec:73-separated}
Put $p=7$, $D=\Q(\sqrt{-3})$, $\eta=\eta_{-3}$, $\xi=\eta_{37}$, and write $\omega$ for the mod-seven cyclotomic character and $\widehat\omega$ for its Teichm\"uller lift. For a fundamental discriminant $d$, $\eta_d$ denotes the associated quadratic character. Choose the embedding of $D$ into $\Q_7$ for which the primitive cube root $\zeta$ reduces to $2$ modulo seven. We use arithmetic Frobenius and write $\langle u\rangle$ for the principal-unit part of $u\in\Z_7^\times$.

The weight-four ordinary CM theta series of conductor $9$ is
\[
 g(z)=\eta_{\rm Ded}(3z)^8=q_z-8q_z^4+20q_z^7-70q_z^{13}+\cdots,
 \qquad q_z=e^{2\pi iz}.
\]
Equivalently its inducing algebraic Hecke character has infinity type $(3,0)$ and conductor $(\sqrt{-3})$; on a principal prime-to-conductor ideal generated by $\alpha\equiv1\bmod\sqrt{-3}$ it takes the value $\alpha^3$. Let $a_0$ be its seven-adic avatar, in the convention in which the induced representation has determinant $\chi_{\rm cyc}^3$. The formula is well defined since units congruent to one modulo $(\sqrt{-3})$ have cube one. Seven splits in $D$ and $a_7(g)=20$ is a unit. The residual character $\bar a_0$ takes values in $\{\pm1\}$ by reduction of cubes in $\F_7^\times$, so the residual ratio on $G_D$ is $\omega^3$.

Put $t=-3+4\zeta$, and let $\rho$ be the quadratic character cut out over $D$ by $\sqrt t$. The norm of $t$ is $37$; the character $\rho$ is ramified at precisely one prime of $D$ above $37$, and it is unramified elsewhere: at two use $t\equiv1\bmod4$ and the monic polynomial $X^2-X+(1-t)/4$ of unit discriminant; at odd primes other than $37$ the radicand is a unit. Put $\xi=\eta_{37}$. Then $\rho\rho^c=\xi|_{G_D}$. For the weight-four arithmetic CM character $a_0$, put $\lambda=a_0\rho$ and $\lambda_W=\lambda(1+W)^\ell$ with $\ell=\log_7\langle a_0\rangle/(3\log_7 8)$. Let $T_W=\operatorname{Ind}_{D}^{\Q}\Z_7[[W]](\lambda_W)$. This is the ordinary CM theta family through a weight-four newform of level $333=9\cdot37$, nebentype $\xi$, and weights $k\equiv4\bmod6$. Indeed the theta-series conductor formula gives level $|d_D|N(\mathfrak f)=333$, and the determinant is the weight character times $\xi$ by its restriction to $G_D$ and its value at complex conjugation. The identity $a_0a_0^c=\chi_{\rm cyc}^3|_{G_D}$ gives $\ell+\ell^c=\log_7\langle\chi_{\rm cyc}\rangle/\log_7 8$; hence the determinant formula below holds also at nonclassical weights. The residual normalized ratio on $G_D$ is $\omega^3\xi$. At seven $\xi(7)=1$ and the two distinct ordinary inertia characters persist.

The coefficient algebra is $I_0=\Z_7[[W]]$. At arithmetic weights $k\equiv4\bmod6$ we use $W=8^{k-4}-1$. Equivalently, the universal determinant is the character
\[
 \xi\chi_{\rm cyc}^3(1+W)^{\log_7\langle\chi_{\rm cyc}\rangle/\log_7 8},
\]
where the exponent is evaluated on each Galois element. The family $\mathbf h$ is the ordinary theta family of $T_W$, and $h$ denotes its weight-four form. Its residual representation $\bar T$ is absolutely irreducible: on $G_D$ the inducing characters differ on inertia at seven, and complex conjugation exchanges the two lines. The ordinary refinement is distinguished by inertia, with unramified quotient.

At the two primes of the minimal tame level the local types are as follows. At three the seed inertia has two distinct eigenvalues of order four: on inertia of $D$ the finite part of $a_0$ is quadratic, and the nontrivial coset acts by an exchange matrix of determinant one, hence with eigenvalues $\pm\sqrt{-1}$. The twist $\rho$ is unramified there. At $37$ inertia has distinct eigenvalues $1,-1$. Wild inertia is trivial for these residual representations and stays trivial on any seven-adic lift because the congruence kernel is pro-seven. For either tame prime $l=3,37$, the tame generator on a lift has distinct residual eigenvalues, hence distinct eigenvalues in characteristic zero. Frobenius conjugation permutes these eigenvalues by their $l$th powers. They are therefore roots of unity of order dividing $l^2-1$, prime to seven for both primes. Thus inertia on the lift is finite of order prime to seven; the same holds uniformly on the CM family, where the weight character is unramified away from seven. 
In particular the residual conductor is exactly $333$, since reduction preserves the finite prime-to-seven inertia actions and their conductor exponents. For minimal deformations at $3,37$ we impose the finite tame inertia relations just described: inertia factors through the cyclic quotient of order dividing $l^2-1$. These relations fix the inertial representation up to strict conjugacy on infinitesimal lifts, by averaging over a finite group of order invertible in the coefficient ring. At the other primes away from seven the minimal condition is unramifiedness.

Put $k=\F_7$ and $\kappa=\xi\omega^3$. The actual residual trace-zero adjoint decomposes as
\[
 \operatorname{ad}^0\bar T=k(\eta)\oplus k(\kappa)\oplus k(\eta\kappa).
\]
The first line is the diagonal trace-zero line in a CM basis; the other two are the swap eigenlines of the off-diagonal pair. The projective image is Klein four. The restrictions of $\eta$ and $\kappa$ to $G_{\Q(\mu_7)}$ are independent, since the quadratic characters of discriminants $-3,37,-111$ do not factor through $\Q(\mu_7)$. In particular $\bar T|_{G_{\Q(\mu_7)}}$ is also absolutely irreducible: $D$ is not contained in $\Q(\mu_7)$ and the inducing ratio remains nontrivial on $G_{D(\mu_7)}$ because $\xi$ does. The proof below uses the actual quadratic inducing ratio and does not require a nonminimal modularity lifting theorem.

\subsection{Two residual class-group tests}\label{sec:adj-tests}
Let $F_0=\Q(\zeta_{21},\sqrt{37})$. Its degree is prime to seven and it contains $\mu_7$. All adjoint characters above factor through this field. For a nontrivial odd character $\tau$ occurring below, write $\widehat\tau$ for its finite-order lift and $B_{1,\widehat\tau^{-1}}$ for the primitive generalized Bernoulli number. The integral Stickelberger annihilator $(\sigma_c-c)\Theta_f$ at its conductor $f$ has $\tau$-component $(\widehat\tau(c)-c)B_{1,\widehat\tau^{-1}}$, with $\Theta_f=f^{-1}\sum_{(a,f)=1}a\sigma_a^{-1}$ (see \cite{Washington,Sinnott80}). For the two characters required here one may take $c\equiv1\bmod21$ and $\xi(c)=-1$, making the first factor a seven-unit. Thus a unit Bernoulli number forces the corresponding class-group component to vanish. Descent from $\Q(\zeta_f)$ and extension to $F_0$ use norm and extension of ideals through extensions of degree prime to seven; one can work in the common cyclotomic field $\Q(\zeta_{777})$.

The two required primitive Bernoulli values are
\begin{equation}\label{eq:73-adj-bern}
 B_{1,\widehat\kappa}\equiv3\pmod7,\qquad
 B_{1,\eta\xi\widehat\omega^2}\equiv1\pmod7,
 \qquad \widehat\kappa=\xi\widehat\omega^3.
\end{equation}
Indeed, at conductors $259$ and $777$ the primitive numerator $\sum_{(a,f)=1}a\theta(a)$ is $42$ modulo $49$ in both cases. The identity $\widehat\omega(a)\equiv a^7\bmod49$ allows the division by seven before reduction modulo seven. Appendix~\ref{app:arithmetic} gives the exact certificate.

\begin{lemma}[The two residual off-diagonal tests]\label{lem:73-adj-tangent}
For cohomology unramified outside seven over $\Q$, the localization map at seven for the odd character $\kappa$ is injective, and the relaxed cohomology for the even character $\eta\kappa$ is zero.
\end{lemma}
\begin{proof}
Write $\Delta=\Gal(F_0/\Q)$ and $C=\operatorname{Cl}(F_0)$. We use the natural action on ideals, and denote the isotypic component of a module by a subscript giving its character. Since $7\nmid|\Delta|$, projection by a character idempotent is exact, both on seven-primary groups and on their reductions. The Stickelberger calculation above gives
\[
 (C/7C)_\kappa=0,\qquad (C/7C)_{\omega(\eta\kappa)^{-1}}=0.
\]
In the second assertion the inverse character in the Bernoulli number is $\eta\xi\omega^2$, while the class-group character itself is $\eta\xi\omega^4$. The same vanishing holds for the corresponding components of $C[7]$: each projected seven-primary finite group vanishes if its reduction modulo seven vanishes.

For the odd character $\kappa$, restriction to $F_0$ identifies an everywhere-unramified class with a $\Delta$-equivariant homomorphism $C/7C\to k(\kappa)$, by class field theory and inflation--restriction. A class unramified outside seven with zero localization at seven has this property. The first vanishing therefore proves injectivity.

For the even character $\nu=\eta\kappa$, put $\beta=\omega\nu^{-1}=\eta\xi\omega^4$. Inflation--restriction (also on inertia, since all restriction indices in $F_0/\Q$ are prime to seven) and the identification $k(\nu)\simeq\mu_7\otimes k(\nu\omega^{-1})$ identify classes unramified outside seven with the $\beta$-component of the Kummer group over $F_0$ unramified outside the primes over seven. If $S_7$ is this set of primes, the latter group fits in the exact sequence
\[
 0\longrightarrow\Ocal_{F_0,S_7}^{\times}/(\Ocal_{F_0,S_7}^{\times})^7
 \longrightarrow H^1(G_{F_0,S_7},\mu_7)
 \longrightarrow\operatorname{Cl}(\Ocal_{F_0,S_7})[7]\longrightarrow0.
\]
The class-group term has zero $\beta$-component by the second vanishing and exactness of character projection. The odd part of the ordinary units modulo seventh powers comes only from roots of unity, since $F_0$ is CM and $u/u^c$ is a root of unity for every unit $u$. The seven-primary roots of unity are $\mu_7$ (the degree of $F_0$ is prime to seven), with character $\omega\ne\beta$. Finally, the valuations of $S_7$-units modulo ordinary units lie in the permutation lattice on primes above seven, which has no $\beta$-component because $\beta$ is nontrivial on inertia at seven. The same holds for its sublattice of valuations, by applying the seven-adic idempotent before reduction. Thus the $\beta$-component of the entire Kummer sequence vanishes, proving the second assertion.
\end{proof}

\subsection{Minimal deformation and Hecke algebras}
\begin{lemma}[Minimal rigidity over coefficient rings]\label{lem:73-minimal-rigidity}
Let $A$ be a complete Noetherian local coefficient algebra over $\Z_7$ with finite residue field containing the residual coefficients, and fix a local weight map $I_0\to A$. Consider lifts of the residual representation of $\mathbf h$ with the determinant prescribed by this map and $\xi$, the distinguished ordinary line and unramified ordinary quotient at seven, unramified outside $\{3,7,37\}$, and at $l=3,37$ inertia factoring through the tame cyclic quotient of order dividing $l^2-1$. Every such lift is strictly equivalent to the corresponding specialization of the CM family (after a common residual identification). In particular the fixed-weight characteristic-zero ordinary tangent space with these minimal conditions is zero at $V_0=T_w[1/7]$ for every $w\in7\Z_7$.
\end{lemma}
\begin{proof}
We use the usual small-extension method of Mazur \cite{Mazur89}; compare the dihedral rigidity criterion of Deo--Wiese \cite{DeoWiese20}. For the relative residual tangent, use the adjoint decomposition and the two Bernoulli unit tests of Lemma~\ref{lem:73-adj-tangent}. The diagonal line is $k(\eta)$ and the two other lines have characters $\kappa,\eta\kappa$. The even relaxed group for $\eta\kappa$ is zero. In the ordinary basis the odd remaining off-diagonal line projects isomorphically to the lower off-diagonal coordinate of the local quotient. The ordinary condition therefore gives zero localization for its class, and injectivity of localization for $\kappa$ gives zero globally. On the diagonal line the fixed determinant and unramified ordinary quotient force the cocycle to be unramified at seven. The tame inertia conditions at $3,37$ make its inertia class zero, by averaging over the finite prime-to-seven inertia quotient. Restriction to the class-number-one field $D$ now gives zero on the diagonal line as well. These arguments remain valid after finite residue-field extension.

For clarity, the passage from tangent vanishing to all coefficient rings can be made without an automorphy lifting theorem. Induct on the successive powers of the maximal ideal of $A$. At any small extension with kernel killed by the maximal ideal, two lifts agreeing on the previous quotient differ by a trace-zero cocycle with coefficients in the residual adjoint tensored with that kernel. The determinant and ordinary and tame constraints give exactly the relative tangent conditions just proved; the ordinary lines can be aligned in the comparison since their residual characters are distinct. A zero cohomology class allows a conjugation by a matrix congruent to one modulo the kernel. Lift the successive conjugations compatibly and take the limit by completeness. Existence of the comparison lift is supplied by the CM family itself. This proves uniqueness for the fixed weight map, including in nonreduced coefficient rings.

For a characteristic-zero tangent over $E[\epsilon]/(\epsilon^2)$ at $V_0$, represent it by a continuous cocycle and choose a stable integral lattice for $V_0$. Multiplying the cocycle by a sufficiently high power of a uniformizer gives a tangent over $\Ocal_E[\epsilon]/(\epsilon^2)$: continuity on the compact global group bounds its coefficients, and the infinitesimally deformed ordinary line can also be made integral by this scaling. The local conditions and the fixed weight are unchanged. The scaled class is zero by the integral statement, hence so is the original rational class. No mod-seven detection of an arbitrary rational Selmer group is being assumed here.
\end{proof}

\begin{theorem}[Minimal ordinary Hecke algebra]\label{thm:73-denom}
The localized full ordinary cuspidal Hecke algebra of minimal tame level $333$ at the residual eigensystem of $h$, in its weight component and with its ordinary refinement, is $I_0$. The CM eigencharacter is this isomorphism. This statement does not invoke a minimal $R=T$ theorem with an absolute-irreducibility hypothesis on $G_{\Q(\mu_7)}$.
\end{theorem}
\begin{proof}
Let $\mathbb T'$ be the localized ordinary Hecke algebra generated over $I_0$ by $U_7$ and the Hecke operators away from $7\cdot333$, as in \cite[Sections~2.3--2.4, arXiv version]{EPW06}. It is finite over $I_0$, has the indicated CM eigencharacter to $I_0$, and carries an integral ordinary rank-two representation by the ordinary Galois representation and control theory of Hida \cite{Hida86}; see \cite[Proposition~2.3.5 and Section~2.4, arXiv version]{EPW06}. Residual absolute irreducibility supplies the representation over the localized algebra; the distinct residual inertia eigencharacters at seven single out the saturated ordinary line and unramified quotient. Use the fixed tame character component: $7\nmid\varphi(333)$, so a local infinitesimal map cannot vary a tame diamond character. We show that every $I_0$-algebra tangent map to $k[\epsilon]/(\epsilon^2)$ is the residual map.

Such a map gives a fixed-determinant ordinary residual tangent. At $3,37$ the finite tame inertia relations hold on the reduced Hecke algebra, by the local type argument and density of classical ordinary specializations; all other tame inertia is trivial. The minimal rigidity lemma therefore shows that this tangent is zero.

It follows that the tangent map on $\mathbb T'$ is trivial: the traces at all good primes, and $U_7$ (the Frobenius eigenvalue on the distinguished unramified quotient), agree with the residual map. These operators generate $\mathbb T'$ over $I_0$. If $A_0=\mathbb T'/\mathfrak m_{I_0}\mathbb T'$, its local maximal ideal has zero cotangent space, so it is zero by Nakayama, and $A_0=k$. Since $\mathbb T'$ is finite over $I_0$, it is generated by 1 over $I_0$ by Nakayama. The CM eigencharacter shows that $I_0\to\mathbb T'$ is injective, giving equality.

For the full algebra, every characteristic-zero form in the localization is new at tame level $333$, since its residual conductor is already $333$. At every classical weight the good-prime eigenvalues and ordinary root now agree with the CM form. Strong multiplicity one and uniqueness of the ordinary refinement show that the full algebra has just the same branch and the same generic rank one. The ordinary cuspidal Hecke algebra is finite flat and reduced (ordinary control and characteristic-zero newform theory); hence its embedding into its generic fiber embeds it into $\Frac I_0$. Integrality and normality of $I_0$ give equality with $I_0$. The irreducible residual representation rules out Eisenstein localization. Thus the primitive CM congruence ideal at this minimal level is the unit ideal.
\end{proof}

\section{Prescribed horizontal level-raising points}\label{sec:73-crossings}
\subsection{The level-raising divisor}\label{sec:cross-divisor}
We retain the CM family of Section~\ref{sec:73-separated}. Consider rational primes $q\equiv1\pmod{21}$ with $\xi(q)=1$. In particular $q$ splits in $D$, $q\equiv1\pmod7$, and $q\nmid N_0p$. Let $\mathfrak q$ be a prime of $D$ over $q$ and choose a generator $\alpha\in\Z[\zeta]$. In the chosen embedding put
\[
 d_q=\frac{\log_7\langle\alpha/\alpha^c\rangle}{\log_7 8}.
\]
Changing the generator by a unit leaves $d_q$ unchanged, and conjugation changes its sign. A prime satisfying these congruence and character conditions with $d_q\in\Z_7^\times$ is called \emph{admissible}. These conditions provide explicit integral roots and arithmetic certificates. Neither the general resonance theorem nor the existence of a new branch at a resonance requires them.

\begin{lemma}[Exact CM level-raising roots]\label{lem:73-crossing-roots}
Assume $d_q\in\Z_7^\times$. Put $\ell_7(q)=\log_7(q)/\log_7(8)$, and define two elements of $7\Z_7$ by
\begin{equation}\label{eq:73-crossing-weights}
 w_{q,\pm}=8^{-3}\exp\bigl(\pm\log_7(q)/d_q\bigr)-1.
\end{equation}
These are distinct. Let $a(W),b(W)$ be the two Frobenius eigenvalues of $T_W$ at $q$ . The level-raising expression is
\begin{equation}\label{eq:73-LR-polynomial}
 \begin{split}
 E_q(W)&=(a(W)+b(W))^2-\frac{a(W)b(W)}{q}(q+1)^2\\
       &=(a(W)-qb(W))(a(W)-q^{-1}b(W)).
 \end{split}
\end{equation}
It satisfies $(E_q)=((W-w_{q,+})(W-w_{q,-}))$ in $I_0$. In particular both of these horizontal primes occur with multiplicity one. Moreover
\begin{equation}\label{eq:73-crossing-residues}
 \frac{w_{q,\pm}}7\equiv-3\pm\frac{(q-1)/7}{d_q}\pmod7.
\end{equation}
\end{lemma}
\begin{proof}
The two character values are units at $q$. Their residual ratio is $\omega^3(q)\xi(q)=1$. At weight four, the algebraic CM character on a generator has its cubic power times a finite root of unity (including the norm-$37$ quadratic twist). Thus the ratio at weight four is precisely the principal-unit part of $(\alpha/\alpha^c)^3$. By the definition of $\lambda_W$ in Section~\ref{sec:73-separated}, the ratio in the family is
\[
 \frac{a(W)}{b(W)}=8^{3d_q}(1+W)^{d_q}.
\]
If the eigenvalues were labelled in the opposite order we would instead use the negative of $d_q$. The binomial powers are integral, and on $1+7\Z_7$ taking a $d_q$th power is a bijection since $d_q$ is a seven-adic unit. Equation~\eqref{eq:73-LR-polynomial} is the ordinary Hecke level-raising expression, as $a(W)b(W)$ is the determinant at $q$. Its two factors, after removing the unit $b(W)$, have the respective unique roots in \eqref{eq:73-crossing-weights}. Their linear coefficients modulo seven are $d_q\bmod7$, so preparation gives a simple monic factor in each case. Since the positive rational prime $q$ is not a root of unity in $\Q_7$, its seven-adic logarithm is nonzero. Hence the two roots are distinct. Finally $8^{-3}\equiv1-21\bmod49$ and $q^{\pm1/d_q}\equiv1\pm(q-1)/d_q\bmod49$, which proves \eqref{eq:73-crossing-residues}.
\end{proof}

\begin{theorem}[Non-CM branches through every tame resonance]\label{thm:73-horizontal-crossing}
Let $q\notin\{3,7,37\}$ be any resonant prime at a weight $w\in7\Z_7$ (as defined in the introduction). There exists a primitive ordinary Hida branch $\mathbf f_{q,w}$ of tame conductor $N_0q$, with the original nebentype component and residual ordinary eigensystem, whose normalized coefficient ring admits an integral specialization at $W=w$ identifying its rank-two Galois representation and ordinary line with those of $T_w$. At classical weights $k\equiv4\bmod6$, $k\ge4$, with the fixed tame character, its primitive $q$-new ordinary specializations are non-CM. The intersection point itself is nonclassical. In particular the assertion holds for both roots of Lemma~\ref{lem:73-crossing-roots}; it does not identify the branches obtained at the two signs or assert that every branch at this level passes through either point.
\end{theorem}
\begin{proof}
We apply Diamond's divisor theorem \cite[Theorem~6C, p.~80]{Diamond89}, in the fixed-character old/new decomposition of his Section~6. To match conventions, write $T_{\rm D}$ for his weight parameter and use the even finite character $\psi=\xi\widehat\omega^2$. His arithmetic specializations are $1+T_{\rm D}=8^{k-2}$ at trivial finite-order weight character, with nebentype $\psi\widehat\omega^{2-k}=\xi$ when $k\equiv4\pmod6$. Thus the weight-algebra isomorphism is $1+T_{\rm D}=8^2(1+W)$, and his extended character at $q$ becomes
\[
 \underline{\psi}(q)=\xi(q)q^2(1+W)^{\log_7\langle q\rangle/\log_7 8}
 =q^{-1}\det T_W(F_q).
\]
Consequently, for any $q\nmid N_0p$, the expression in Theorem~6C is
\[
 E_q(W)=\operatorname{tr}(T_W(F_q))^2-\frac{(q+1)^2}{q}\det T_W(F_q),
\]
which specializes to \eqref{eq:73-LR-polynomial} in the admissible case. The resonance hypothesis is exactly $E_q(w)=0$. Here $p=7$ is odd, the original tame conductor is $333$, $7\nmid\varphi(333)333q$, and $q$ is prime to the original level and to seven. The CM family is ordinary and primitive at $333$, with absolutely irreducible, distinguished residual representation by Section~\ref{sec:minimal}. We use level $333q$ with the character at $q$ trivial, not all possible tame characters at $q$; the $q$-new space in Diamond's theorem has this same fixed character. The fixed-character divisor assertion in Diamond's Section~6 requires $q$ prime to the original level and $p$; it imposes no unit-slope condition and does not require $7\nmid q-1$. No residual modularity lifting input is used.

For precision about the specified point, take the finite splitting coefficient extension of $\Frac(I_0)$ in Diamond's theorem and its integral closure $A_0$ of $I_0$. It may be enlarged to contain the coefficients of the finitely many congruent $q$-new eigenfamilies. For each height-one prime $P$ of $A_0$ above $(W-w)$, the level-raising expression has positive valuation at $P$. The theorem gives congruence ideals between $\mathbf h$ and $q$-new eigenfamilies whose sum of effective divisors dominates that of $E_q$. Thus at least one of those families is congruent to $\mathbf h$ modulo $P$, at all Hecke operators away from the levels. This is the same intersection mechanism as in \cite[Proposition~5.2.2, arXiv version]{EPW06}, but we have specified a horizontal prime rather than merely obtained an unspecified height-one intersection. The residue domain $A_0/P$ is finite integral over $I_0/(W-w)=\Z_7$, and embeds into the ring of integers of a finite extension of $\Q_7$. Denote a sufficiently large such ring by $\Ocal'$. The congruence modulo $P$ gives equality of specialized eigenvalues in $\Ocal'$ and consequently their residual congruence in its residue field. Passing from the coefficient algebra of the eigenfamily to its normalization can be done in the same finite extension (or by a further finite extension and a prime over $P$). We choose the local component through the resulting integral point.

The new family has tame level exponent one at $q$ and the old residual conductor at $3,37$, which cannot drop by the local type calculation of Section~\ref{sec:minimal}. Its generic conductor is therefore $333q$. Ordinary control gives $q$-new primitive ordinary specializations in the indicated classical range; a form of this conductor and tame character is non-CM, since the special local representation at $q$ has nonzero monodromy. The characteristic-zero intersection is nonclassical: at a classical holomorphic weight the spherical CM Frobenius ratio has complex absolute value one, whereas here its value is $q$ or $q^{-1}$.

At the intersection, equality of Hecke traces on a dense set of Frobenius elements gives equality of traces of the two specialized Galois representations. The induced CM representation is absolutely irreducible, already by the residual absolute irreducibility. Equality of traces therefore gives an isomorphism over the fraction field of $\Ocal'$. The lattices are isomorphic as integral representations: scale the isomorphism so that it maps one lattice into the other and has a nonzero residual map; that map must be an isomorphism by residual irreducibility, so Nakayama gives equality of the lattices under this map. At seven the ordinary line is identified as well, because the residual inertia characters are distinct and the unramified quotient is prescribed. More explicitly at the CM specialization the two characters on the split decomposition group have different inertia restrictions, one nontrivial modulo seven and the other unramified. The only stable line with unramified quotient is the former line. The saturated integral ordinary lines must agree under the isomorphism. This establishes the required primitive coefficient and flag comparison at the nonclassical point. 
\end{proof}

\subsection{Explicit primes and arbitrarily close crossings}
\begin{proposition}[Explicit primes and infinitely many disjoint choices]\label{prop:73-crossing-primes}
There are disjoint infinite sets of allowed rational primes $\mathcal Q_1,\mathcal Q_2$, containing respectively $337$ and $113779$, with $d_q$ a unit, such that
\[
 \begin{array}{c|c}
 q\in\mathcal Q_1 & w_{q,\pm}/7\bmod7\in\{3,5\}\\
 q\in\mathcal Q_2 & w_{q,\pm}/7\bmod7=4.
 \end{array}
\]
In particular any two crossing weights chosen from the different sets have difference of seven-adic valuation exactly one.
\end{proposition}
\begin{proof}
We give a small exact arithmetic certificate. Use the embedding $\zeta\equiv30\pmod{49}$ (so $\zeta\equiv2\pmod7$) and take generators $\alpha=a+b\zeta$ as follows. Let $r=\alpha/\alpha^c\bmod49$ and $c_q=(q-1)/7\bmod7$.
\[
\begin{array}{r|rr|rrr|rr}
q&a&b&r&d_q\bmod7&c_q&w_{q,+}/7&w_{q,-}/7\\ \hline
337&-8&-21&8&1&6&3&5\\
113779&-27&-350&15&2&0&4&4
\end{array}
\]
The last columns are residues modulo seven. Both numbers are prime by trial division to their square roots and satisfy $q\equiv1\pmod{21}$ and $\xi(q)=1$. The norms $a^2-ab+b^2$ equal $q$. Since $r^6\equiv1\bmod7$, the logarithm gives $d_q\equiv((r^6-1)/7)6^{-1}\pmod7$, evaluated using the residue modulo $49$. The displayed data can be independently checked with the integer-only certificate in Appendix~\ref{app:arithmetic}.

For the infinite families take the ray modulus $49\cdot3\cdot37\,\Ocal_D$ and the two ray classes of the principal ideals generated by the displayed $\alpha$'s. By the prime ideal theorem in ray classes (equivalently Chebotarev in the corresponding ray class extension), each contains infinitely many prime ideals of absolute residue degree one: the primes of larger degree have density zero in the prime ideal count. The class number of $D$ is one. A prime ideal in the same ray class has a generator congruent to the displayed generator modulo this modulus, by the definition of the ray class relation. Its rational prime norm is consequently congruent to the displayed rational norm modulo $49\cdot3\cdot37$. Thus it satisfies the required congruence and character conditions, and the computations modulo $49$ of both $c_q$ and $d_q$ remain unchanged in the fixed embedding. The two rational prime sets are disjoint because their norms have different residues modulo $49$ ($43$ and $1$). Exchanging a prime and its conjugate only switches the two signs in the crossing-weight set. Formula~\eqref{eq:73-crossing-residues} proves all the conclusions.
\end{proof}

\begin{example}[A smaller admissible prime]\label{ex:127}
The prime $127$ has generator $\alpha=13+6\zeta$ of norm $127$. One has $127\equiv1\pmod{21}$, $\xi(127)=1$ and $d_{127}\equiv5\pmod7$. Its two weights satisfy $w_{127,+}/7\equiv2$ and $w_{127,-}/7\equiv6\pmod7$. Thus Theorem~\ref{thm:73-horizontal-crossing} applies at tame level $333\cdot127=42291$. The exact residues are certified in Appendix~\ref{app:arithmetic}; they are not calculations of a $q$-new eigenpacket or of $e_q$.
\end{example}

\begin{example}[A nonadmissible resonance]\label{ex:139}
The prime $139$ is split in $D$, with generator $\alpha=13+10\zeta$ of norm $139$. It satisfies $139\equiv-1\pmod7$ and $\xi(139)=1$, and $d_{139}\equiv6\pmod7$ (Appendix~\ref{app:arithmetic}). The residual inducing ratio at $139$ is $-1$. Hence, in the same orientation convention as in Lemma~\ref{lem:73-crossing-roots}, the ratio in the family is $-8^{3d_{139}}(1+W)^{d_{139}}$. Since $\langle139\rangle=-139$, the two distinct resonant weights in $7\Z_7$ are
\[
 w_{139,\pm}=8^{-3}\exp\bigl(\pm\log_7\langle139\rangle/d_{139}\bigr)-1.
\]
Theorem~\ref{thm:73-horizontal-crossing} therefore applies at both weights at tame level $333\cdot139=46287$, although $139$ is not admissible. The appendix gives their higher-precision residues.
\end{example}

For the remainder of this subsection return to the admissible primes. Put $w_*=8^{-3}-1$ and set
\[
 L_q=\log_7\langle\alpha/\alpha^c\rangle,\qquad
 \tau_q=\frac{\log_7 q}{L_q},\qquad d_q=L_q/\log_7 8.
\]
The two crossing weights satisfy
\begin{equation}\label{eq:73-tau-weight}
 \frac{\log_7(8^3(1+w_{q,\pm}))}{\log_7 8}=\pm\tau_q.
\end{equation}
\begin{theorem}[Arbitrarily large contact with a fixed horizontal point]\label{thm:73-fixed-distance}
Fix any admissible prime $q$, a choice of $\mathfrak q$ above it, and one sign $\epsilon\in\{+1,-1\}$. Put $t=v_7(q-1)$. For every integer $m\ge\max(2,t)$ there are infinitely many admissible rational primes $q'\ne q$, with a choice of prime above each, such that
\[
 {\ v_7(q'-1)=t,\qquad
 v_7(w_{q',\epsilon}-w_{q,\epsilon})=m.\ }
\]
One may moreover require $q'\equiv q\pmod{3\cdot37}$ and $d_{q'}\equiv d_q\pmod{7^m}$. In particular no change of the original prime, the original CM point, or its valuation stratum is needed to produce unbounded contact lengths.
\end{theorem}
\begin{proof}
Take a generator $\alpha\in\Ocal_D$ of norm $q$ of the fixed prime. Choose $k\in\{1,\ldots,6\}$; if $m=t$, exclude the single residue for which $(q-1)/7^t+2k\equiv0\pmod7$. Prescribe the following ray residue for a generator $\alpha'$:
\[
 \alpha'\equiv (1+7^m k)\alpha\pmod{7^{m+1}\Ocal_D},\qquad
 \alpha'\equiv\alpha\pmod{3\cdot37\Ocal_D}.
\]
The residue is a unit modulo the entire modulus. The class-number-one property and the prime ideal theorem in ray classes give infinitely many prime ideals of residue degree one with a generator satisfying these congruences. Their norms $q'$ are rational primes, and excluding the finitely many primes of norm $q$ leaves infinitely many distinct rational primes. The norm and ratio congruences at seven are
\[
 q'\equiv q(1+2k7^m)\pmod{7^{m+1}},\qquad
 \alpha'/\alpha'^c\equiv\alpha/\alpha^c\pmod{7^{m+1}}.
\]
The latter holds at both split places since the rational multiplier cancels. Thus $d_{q'}-d_q\in7^m\Z_7$, by taking the logarithm and dividing by $\log_7 8$, whose valuation is one. In particular $d_{q'}$ is a unit. The norm congruence, and the tame congruences, give admissibility and $v_7(q'-1)=t$: if $m>t$ this is immediate, and if $m=t$ it follows from the exclusion in the choice of $k$.

Write $y_q=\log_7(q)/d_q\in7^t\Z_7^\times$. The logarithm is an isometry on the principal-unit group, so
\[
 \log_7(q')-\log_7(q)\equiv2k7^m\pmod{7^{m+1}}.
\]
In the identity
\[
 y_{q'}-y_q=\frac{\log_7(q')-\log_7(q)}{d_{q'}}
       +\log_7(q)\left(\frac1{d_{q'}}-\frac1{d_q}\right),
\]
the first term has valuation $m$ and the second has valuation at least $t+m\ge m+1$. Therefore $v_7(y_{q'}-y_q)=m$. The exponential is an isometry on $7\Z_7$; multiplying its difference by $8^{-3}$ and allowing either fixed sign proves the claimed exact distance by \eqref{eq:73-crossing-weights}.
\end{proof}

\section{Distribution of crossings and the classical bound}\label{sec:73-fixed-crossings}
\subsection{Which primes occur?}
For a split prime $q$ outside $3,7,37$, use $L_q$ and $d_q$ as above, without any unit assumption. Set $u_q=\log_7(q)/\log_7 8$ and write $v=v_7$, normalized by $v(7)=1$. Denote by $\mathcal R$ the rational primes having at least one resonance in $7\Z_7$ and by $\mathcal A$ the admissible primes.

\begin{theorem}[Classification and distribution]\label{thm:density}
A prime outside $3,7,37$ belongs to $\mathcal R$ exactly when
\begin{equation}\label{eq:filter}
 q\equiv1\bmod3,\qquad q\equiv\pm1\bmod7,\qquad
 \xi(q)=1,\qquad v(u_q)\ge v(d_q).
\end{equation}
It then has exactly the two weights in \eqref{eq:73-crossing-weights}, with $\log_7$ killing the Teichm\"uller factor. The natural densities among rational primes are
\[
 \mathrm{dens}(\mathcal R)=7/96,\qquad
 \mathrm{dens}(\mathcal A)=1/28.
\]
For either $\mathcal S=\mathcal R$ or $\mathcal A$, let $\pi_{\mathcal S}(X)$ count its primes up to $X$. For $a\in7\Z_7$ and $n\ge1$,
\[
 \lim_{X\to\infty}
 \frac{\sum_{q\in\mathcal S,\,q\le X}\ \sum_{\epsilon=\pm1}
 {\bf1}_{a+7^n\Z_7}(w_{q,\epsilon})}{2\pi_{\mathcal S}(X)}
 =7^{1-n}.
\]
\end{theorem}
\begin{proof}
Inert primes have ratio $-1$. At a split prime, reduction gives $q^3\xi(q)=q^{\pm1}$ in $\F_7^\times$. The left side is a sign, so this is equivalent to the two conditions at seven and $37$ in \eqref{eq:filter}. The Teichm\"uller factors then agree exactly for both signs. Taking principal-unit logarithms leaves
\[
 \left(3+\log_7(1+w)/\log_7 8\right)d_q=\pm u_q .
\]
Neither logarithm defining $d_q,u_q$ vanishes, by the valuations of $\alpha/\alpha^c$ at the two split primes and the fact that $q$ is not a root of unity. The parenthesis maps $7\Z_7$ bijectively onto $\Z_7$, giving the test and both roots. No integral simplicity claim for nonunit $d_q$ is needed.

Count degree-one prime ideals of $D$ first, thus retaining an orientation. For any $j\ge1$, the prime ideal theorem in ray classes modulo $37\cdot7^{j+1}\Ocal_D$ gives uniform distribution of generators modulo this modulus up to global units. Indeed the ray class group is the quotient of the residue unit group by the image of $\Ocal_D^\times$, since the class number is one. For unit-invariant tests we may sample uniformly before taking the quotient. Higher-degree prime ideals contribute $O(\sqrt X)$ to this count. At seven the two residues are independent uniform units $z_1,z_2$ modulo $7^{j+1}$. Their Teichm\"uller parts determine the norm modulo seven, uniformly in $\F_7^\times$. Independently, the two coordinates $b_i=\log_7(z_i)/\log_7 8\bmod 7^j$ are uniform. Thus
\[
 (u_q,d_q)=(b_1+b_2,b_1-b_2)\pmod{7^j}
\]
is uniform, since the determinant is $-2$. At $37$ the norm on residue units is surjective ($37$ splits), so $\xi(q)$ is independently balanced. All tests on the norm and these logarithms are unaffected by global units.

Each split rational prime gives two ideals, exchanging the signs of $d_q$ and hence of the weight parameter $u_q/d_q$. For the symmetric tests in the statement the prime ideal count has to be divided by two to obtain the rational count. The first three conditions of \eqref{eq:filter} therefore have density $\tfrac12\cdot\tfrac26\cdot\tfrac12=1/12$. For admissibility keep only $+1$ modulo seven and require $d_q$ a unit, giving $\tfrac12\cdot\tfrac16\cdot\tfrac12\cdot\tfrac67=1/28$.

Conditional on the finite conditions, write $U,D'$ for two independent Haar variables on $\Z_7$ modelling $u_q,d_q$. The contribution at $v(D')=k$ is
\[
 \Pr(v(D')=k,\ U\in7^k\Z_7)=\tfrac67\,7^{-2k}.
\]
Its sum for $k\ge0$ is $7/8$. On this stratum, for each fixed $D'$ the quotient $U/D'$ is uniform on $\Z_7$, since $U/7^k$ is uniform and $D'/7^k$ is a unit. This includes the admissible stratum $k=0$. These probabilities give natural densities directly. For $k<K$ every quotient test modulo $7^h$ is determined modulo $7^{K+h}$, and the omitted set has relative upper density at most $7^{-K}$ by the test $d_q\equiv0\bmod7^K$. Letting $K$ tend to infinity proves the asserted limits. Finally $z\mapsto8^{-3}\exp(z\log_7 8)-1$ sends residue classes modulo $7^{n-1}$ bijectively onto the balls modulo $7^n$ in $7\Z_7$ by the logarithmic isometry. This proves the weight assertion with multiplicities.
\end{proof}

\subsection{A classical bound at a fixed weight}

Fix any $w\in7\Z_7$ and let $V_0=T_w[1/7]$, allowing a finite extension $E/\Q_7$ of the coefficient field. Write $x=W-w$. A rational prime $l\notin\{3,7,37\}$ is called resonant at $w$ if the ratio of the two eigenvalues of $V_0(\mathrm{Fr}_l)$ is $l$ or $l^{-1}$. This is equivalent to $l$ being an eigenvalue of conjugation by Frobenius on $\operatorname{ad}^0 V_0$. No admissibility congruence or unit condition on a logarithmic slope is imposed.

\begin{remark}[The splitting interpretation]
Write $\tau=3+\log_7(1+w)/\log_7 8$. On ideals of $D$ prime to seven define
\[
 (\alpha)\longmapsto
 \big(\log_7 N(\alpha)-\tau\log_7(\alpha/\alpha^c)\big)/\log_7 8 .
\]
This is independent of the generator. Modulo $7^j$ it factors through the ray class group of modulus $7^{j+1}$ by the logarithm congruence. By reciprocity it defines a $\Z_7$-extension after identifying its image with $\Z_7$. Indeed on rational generators the norm term survives and the ratio term vanishes. The character plus its conjugate is twice the nonzero norm character, so the extension is not anticyclotomic. After the finite conditions in \eqref{eq:filter}, resonance means precisely that one of the two oriented primes splits completely in this extension. Emsalem's bound of two completely split finite places in this setting \cite{Emsalem} therefore applies. We give the direct six-exponentials proof as it also treats algebraic weights and identifies the logarithms needed in Section~\ref{sec:double-resonance}.
\end{remark}

\begin{theorem}[At most two tame resonance directions at every CM weight]\label{thm:73-all-resonance}
At any $w\in7\Z_7$ there are at most two resonant rational primes outside $\{3,7,37\}$. If $w$ is algebraic over $\Q$, there is at most one. Every resonant prime splits in $D$, and its characteristic-zero level-raising expression has a simple zero at $w$. In particular this bound applies to all additional tame primes, not just the admissible primes of Section~\ref{sec:73-crossings}.
\end{theorem}
\begin{proof}
An inert prime has trace zero for the induced CM representation, so the ratio of its two nonzero eigenvalues is $-1$, which is not $l^{\pm1}$. At a split prime choose a generator $\alpha$ of one prime of $D$ above $l$. Set $r_l=\alpha/\alpha^c$ and $L_l=\log_7\langle r_l\rangle$. Class number one gives the generator, and its ambiguity by a root of unity does not affect $L_l$. It is nonzero, since otherwise $r_l$ would be a root of unity, contradicting its valuations at the two primes above $l$.

By the definition of $\lambda_W$ in Section~\ref{sec:73-separated}, the ratio of the two CM Frobenius eigenvalues has principal-unit part with logarithm
\[
 \left(3+\frac{\log_7(1+W)}{\log_7 8}\right)L_l .
\]
The omitted finite conductor and Teichm\"uller factors have logarithm zero. Orient the split prime at each resonance so that this ratio at $w$ is $l$. With $\tau=3+\log_7(1+w)/\log_7 8$, the resonance equation implies $\tau L_l=\log_7 l$. Distinct such $L_l$ are linearly independent over $\Q$: after clearing denominators an additive relation would make the corresponding product of the $r_l$ a root of unity, since the kernel of $\log_7$ on $\Z_7^\times$ is finite. Taking the valuation at each selected prime above $l$ then forces its exponent to vanish. Moreover $\tau$ is irrational: a rational equality $\tau=a/b$ would give $r_l^a l^{-b}$ a root of unity; its two valuations imply $a=b=0$. The $7$-adic exponentials of the $L_l$ and of $\tau L_l$ are the algebraic numbers $\langle r_l\rangle$ and $\langle l\rangle$. They lie in the convergence range. The $\Z$-span of the three independent $L_l$ is free of rank three and lies, together with its image under multiplication by $\tau$, in the exponential convergence disc. The two exponentials are algebraic on this span because they are algebraic on its generators. Serre's six-exponentials theorem \cite[Th\'eor\`eme~1]{Serre66} excludes three such primes. If $w$ is algebraic and there are two, add $\log_7 8$, independent of $L_1,L_2$ by taking valuations at the distinct split primes and using $\log_7 8\ne0$; its two corresponding exponentials are $8$ and $8^3(1+w)$. The same theorem excludes this case. This argument is insensitive to the finite factors in the ratio or to whether $L_l/\log_7 8$ is a unit.

At a resonance the two factors of the expression $H_l=(a-lb)(a-l^{-1}b)$ have exactly one vanishing factor, since $l\ne l^{-1}$ in characteristic zero. The derivative of $a/b$ with respect to $W$ is its value times $L_l/((1+w)\log_7 8)$, which is nonzero. This proves simplicity over $E$, without asserting any integral preparation degree at the residual closed point.
\end{proof}

\begin{corollary}[Coincidence classes of admissible primes]\label{thm:73-six-exponentials}
For distinct admissible primes, the unordered pairs $\{w_{q,+},w_{q,-}\}$ are either equal or disjoint. A coincidence class has at most two primes, and at most one if its weights are algebraic over $\Q$. Under the $7$-adic four-exponentials statement all classes are singletons.
\end{corollary}
\begin{proof}
The two weights are the images of $\{\tau_q,-\tau_q\}$ under the injective map $z\mapsto8^{-3}\exp(z\log_7 8)-1$. Sharing one weight is equivalent to sharing both, and Theorem~\ref{thm:73-all-resonance} bounds the class size. The assertion with this extra input follows by applying the four-exponentials statement to two independent logarithms $L_q$ and the multipliers $1,\tau_q$ after orienting their primes to make the signs agree.
\end{proof}

\begin{corollary}[Pairwise distinct weights at arbitrary prescribed raising primes]\label{cor:73-choice-all}
For any set of distinct admissible rational primes, finite or infinite, one can choose one crossing weight for each prime so that all chosen weights are distinct. In particular for any prescribed collection with $v_7(q-1)\ge2$, all weights lie in $w_*+49\Z_7$ and every two chosen weights have finite difference valuation at least two. For each such prime one may choose the non-CM branch through that point supplied by Theorem~\ref{thm:73-horizontal-crossing}.
\end{corollary}
\begin{proof}
Partition the set into the equality classes of unordered weight pairs of Theorem~\ref{thm:73-six-exponentials}. Distinct classes have disjoint weight pairs. Each singleton has two available choices; in each doubleton assign the two different weights, one to each prime. This is also a construction for an infinite set (one can order the rational primes and choose a fixed orientation in each class). The last assertions follow from \eqref{eq:73-crossing-weights} and $v_7(d_q)=0$.
\end{proof}

\section{The global relation ideal for arbitrary tame sets}\label{sec:73-multiresonance}
We establish the Galois deformation presentation before comparing it with the Hecke algebra. The proof implements B\"ockle's local-to-global presentation principle \cite[Theorems~3.1 and~5.2]{Boeckle07} in this characteristic-zero ordinary setting. Theorem~5.2 there bounds the additional global relations by a dual Selmer dimension. Here we verify its vanishing directly and identify generators of the kernel in trace coordinates. The argument requires minimal and dual tangent vanishing, but not the existence of any new automorphic component.

Fix $w\in7\Z_7$, $V_0=T_w[1/7]$ over $E$, and $x=W-w$. For a finite set $Q$ of extra tame primes outside $\{3,7,37\}$ let $\Sigma=\{3,7,37,\infty\}\cup Q$ and $G=G_{\Q,\Sigma}$ be the global Galois group unramified outside $\Sigma$. The determinant is prescribed by the weight $x$. At $Q$ first impose unramifiedness, and then consider the relaxed problem allowing arbitrary inertia there. Put $M=\operatorname{ad}^0 V_0$ and $M^*=\operatorname{Hom}_E(M,E)(1)$. Write $L_v^0\subset H^1(\Q_v,M)$ for the fixed-weight minimal tangent subspace, and $L_v^{\rm rel}$ for the same space except that it is full at $Q$. The dual tangent Selmer groups use the local Tate annihilators of these subspaces. They are not cyclotomic Greenberg Selmer modules.

\subsection{Invariant coordinates and local tame equations}
For a local Artinian $E$-algebra $A$ with residue field $E$ and maximal ideal $\mathfrak n$, use the finite-dimensional $E$-vector-space topology. A deformation is a continuous representation $\rho_A$ reducing to $V_0$, up to conjugation by matrices reducing to the identity over $E$, together with a weight $x_A\in\mathfrak n$. Its determinant is the specialization at $W=w+x_A$. We require the distinguished ordinary line at seven with unramified quotient, the finite tame inertia relations at $3,37$ of Lemma~\ref{lem:73-minimal-rigidity}, and unramifiedness outside $\Sigma$. At primes in $Q$ we allow arbitrary ramification. Write $\mathcal D_Q(A)$ for this functor, and $\mathcal D_q$ if $Q=\{q\}$. The ordinary line is uniquely determined by the distinct inertia eigencharacters, so it may equivalently be included as part of the data. These deformations are of $V_0$ in characteristic zero, rather than deformations of $\bar T$ at the residual closed point.

Fix a resonant prime $q\in Q$. Choose arithmetic Frobenius $F$ at $q$, a lift $\sigma$ of a topological generator of the pro-seven part of tame inertia, and an element $g\in G$ whose image in $\Gal(D/\Q)$ is nontrivial. In a CM basis order the two Frobenius eigenvalues of $V_0$ as $q\lambda,\lambda$. Define invariant functions of a deformation by
\begin{align*}
 H(\rho_A)&=\operatorname{tr}(\rho_A(F))^2-\frac{(q+1)^2}{q}\det(\rho_A(F)),\\
 T(\rho_A)&=\operatorname{tr}\big((\rho_A(\sigma)-1)\rho_A(g)\big).
\end{align*}
Both have zero constant term and are independent of the choice of representative in the strict equivalence class. The choices of $F,\sigma,g$ will be kept fixed. The image of $g$ under $V_0$ has both off-diagonal entries nonzero, since $V_0$ is induced from a character of $G_D$ and its two lines on $G_D$ are the Frobenius eigenlines at this split prime.

\begin{lemma}[The exact tame deformation equation]\label{lem:73-tame-equation}
For every $A$ as above and every element of $\mathcal D_Q(A)$,
\[
                        H(\rho_A)T(\rho_A)=0.
\]
Moreover $T(\rho_A)=0$ if and only if $\rho_A$ is unramified at $q$. These assertions hold even when $A$ is nonreduced.
\end{lemma}
\begin{proof}
The image of inertia lies in $1+M_2(\mathfrak n)$, since $V_0$ is unramified at $q$. Each compact subgroup of this nilpotent group is pro-seven: filter it by $1+M_2(\mathfrak n^i)$, whose successive quotients are compact subgroups of finite-dimensional additive $E$-vector spaces and hence pro-seven. Thus wild inertia at $q\ne7$ acts trivially, and the action factors through the pro-seven quotient of tame inertia. Set $N=\log\rho_A(\sigma)$; the logarithm and exponential are finite polynomials on the nilpotent ideal. The tame relation for arithmetic Frobenius yields
\[
                      \rho_A(F)N\rho_A(F)^{-1}=qN.
\]
The distinct base-point eigenvalues $q\lambda,\lambda$ lift uniquely to $a,d\in A^\times$, and the Frobenius matrix is diagonalizable over $A$ using the two spectral idempotents. In a basis reducing to the ordered CM basis, the displayed relation kills both diagonal entries of $N$ (since $q-1\in E^\times$) and the lower-left entry (since $d/a-q$ has nonzero residue $q^{-1}-q$). Hence
\[
                     N=\begin{pmatrix}0&n\\0&0\end{pmatrix},\qquad (a-qd)n=0.
\]
In particular $\rho_A(\sigma)-1=N$. The lower-left entry of $\rho_A(g)$ is a unit, so $T=n\rho_A(g)_{21}$ and $T=0$ is equivalent to $N=0$, equivalently unramifiedness. Finally
\[
 H=(a-qd)(a-q^{-1}d),
\]
where the second factor is a unit since its reduction is $(q-q^{-1})\lambda$. This proves the exact equation.
\end{proof}

\subsection{Vanishing of the minimal dual tangent obstruction}
\begin{lemma}[Exact tangent localization and local-to-global lifting]\label{lem:73-multi-PT}
For the minimal conditions both the fixed-weight tangent Selmer group and its dual are zero. For the relaxed conditions the dual is still zero, and the fixed-weight tangent space maps isomorphically onto
\[
 \bigoplus_{l\in Q} H^1(\Q_l,M)/H^1_{\rm unr}(\Q_l,M).
\]
The summand is one-dimensional at a resonant prime and zero otherwise. In addition, for the relaxed deformation problem, given a global deformation over an Artinian $E$-algebra $A$ and a small extension $A'\twoheadrightarrow A$ with prescribed lifted weight, a global lift satisfying the relaxed local conditions exists whenever lifts satisfying those conditions exist at all the relevant places. This asserts existence in the local conditions, not realization of arbitrary specified local strict-equivalence classes. The set of global lifts, when nonempty, can be acted on by fixed-weight tangents tensored with the small-extension kernel.
\end{lemma}
\begin{proof}
The minimal relative tangent is zero by Lemma~\ref{lem:73-minimal-rigidity}. That lemma's proof applies at all $w\in7\Z_7$: the residual representation and ordinary flag remain the same, and the minimal CM comparison lift exists at every weight. Adding extra primes while imposing unramifiedness does not change the minimal tangent group.

Here is the needed dual dimension calculation, which is essential for the higher-order argument. Global invariants of $M$ vanish by absolute irreducibility. Global invariants of $M^*$ vanish already at seven: there the split adjoint has diagonal character $1$ and off-diagonal characters $\theta,\theta^{-1}$ with residual inertia ratio $\overline\theta=\omega^{\pm3}$. After the Tate twist none of $1,\theta,\theta^{-1}$ has trivial inertial character. At seven the ordinary local tangent consists of the unramified diagonal direction and the upper off-diagonal extension direction (in a basis with the distinguished ordinary line first). The latter has $H^1$ dimension one by local duality and Euler characteristic, since both its degree-zero group and its Tate-dual degree-zero group vanish. Thus $\dim L_7^0=2$ and $\dim H^0(\Q_7,M)=1$. At each tame prime, with fixed finite inertia type or with unramifiedness, the local tangent is the cohomology of Frobenius on $M^{I_l}$ and its dimension is $\dim H^0(\Q_l,M)$; the fixed finite inertia condition is justified by averaging over its finite quotient. At the real place the invariant dimension is one since $V_0$ is odd. Hence the Greenberg--Wiles dimension formula over $E$ gives
\[
 \dim\Sel_{L^0}(M)-\dim\Sel_{(L^0)^\perp}(M^*)=1-1=0.
\]
The dual group is therefore zero. Relaxation enlarges local tangent subspaces, so the relaxed dual is a subgroup of the zero minimal dual. The Poitou--Tate exact sequence for $L^0$ now gives surjectivity of the global $H^1$ onto the sum of the local quotients. Restricting to the kernel of the quotients outside $Q$ proves the claimed isomorphism, since its kernel is the minimal tangent group. At an unramified tame prime, restriction to inertia identifies the quotient of local $H^1$ with the $l$-eigenspace of $\operatorname{Ad}(V_0(\mathrm{Fr}_l))$: use inflation--restriction for the unramified quotient, of $7$-cohomological dimension one, and the pro-seven tame inertia quotient. It has the indicated dimension, since at resonance the two eigenvalues are distinct.

For the lifting statement, let $A'\twoheadrightarrow A$ be a small extension with kernel $J$ annihilated by the maximal ideal, and fix the determinant over $A'$ via the prescribed weight. The obstruction to a global representation lift with this determinant is a class in $H^2(G,M)\otimes_E J$. This follows by lifting the matrix-valued cochains using a continuous $E$-linear section of the surjection of finite-dimensional coefficient spaces, and correcting their determinants using the scalar square root near one; the multiplicative error is a trace-zero $2$-cocycle. Local lifts make the restrictions of this obstruction zero. For clarity let $\Sigma=\{3,7,37,\infty\}\cup Q$, write $L=L^{\rm rel}$ and use rational Poitou--Tate duality, with $(-)^\vee=\operatorname{Hom}_E(-,E)$. Its relevant exact sequences are (cf. \cite{Nekovar06})
\begin{align*}
 H^1(G,M)&\longrightarrow\bigoplus_{v\in\Sigma} H^1(\Q_v,M)/L_v\\
 &\longrightarrow\Sel_{L^\perp}(M^*)^\vee\longrightarrow H^2(G,M)
 \longrightarrow\bigoplus_{v\in\Sigma}H^2(\Q_v,M),\\
 \ker\Big(H^2(G,M)&\longrightarrow\bigoplus_{v\in\Sigma}H^2(\Q_v,M)\Big)
 \simeq\operatorname{Sha}^1_\Sigma(M^*)^\vee,
\end{align*}
where $\operatorname{Sha}^1_\Sigma(M^*)=\ker(H^1(G,M^*)\to\bigoplus_{v\in\Sigma}H^1(\Q_v,M^*))$. These follow from the usual integral duality by passing to stable lattices, inverse limits and inverting seven; the rational local spaces are finite-dimensional. In particular the first localization is surjective because $\Sel_{L^\perp}(M^*)=0$, and the last localization in degree two is injective because $\operatorname{Sha}^1_\Sigma(M^*)\subset\Sel_{L^\perp}(M^*)=0$. This is the standard local-to-global obstruction and adjustment method (compare \cite{Boeckle07,Booher19}) for these continuous $E$-coefficients. The vanishing of the degree-two kernel gives a global lift; surjectivity in degree one then lets us adjust it by a global trace-zero cocycle to meet the local conditions, by matching the local lifts modulo their local tangent spaces. At fixed lifted weight the difference between lifts is governed by $H^1(G,M)\otimes J$, and membership in the local deformation conditions is governed by the corresponding $L_v^{\rm rel}\otimes J$. This last assertion can also be seen directly by linearizing the inertia relations, determinant, and distinguished ordinary line on the square-zero ideal. It proves both claims about lifting. No modularity lifting theorem is used.
\end{proof}

\subsection{The full global relation ideal}
Let $q_1,\ldots,q_r$ be the resonant primes in $Q$, so $0\le r\le2$ by Theorem~\ref{thm:73-all-resonance}. For each $q_i$ choose a Frobenius $F_i$, a generator $\sigma_i$ of the pro-seven tame inertia quotient and order the CM eigenbasis so that the eigenvalues at the base point are $q_i\lambda_i,\lambda_i$. Let $c$ be the same complex conjugation for all primes. Define invariant functions on deformations by
\[
 H_i=\operatorname{tr}(\rho(F_i))^2-\frac{(q_i+1)^2}{q_i}\det\rho(F_i),\qquad
 T_i=\operatorname{tr}((\rho(\sigma_i)-1)\rho(c)).
\]
The notation $H_i$ here denotes a trace function, not a cohomology group. At each resonance the local calculation of Lemma~\ref{lem:73-tame-equation} gives $H_iT_i=0$ and $T_i=0$ if and only if inertia is trivial. At a nonresonant prime $l\in Q$ every deformation is unramified: the same nilpotent logarithm argument gives $(\operatorname{Ad}\rho(F)-l)N=0$, and this operator is invertible by its reduction over $E$. Wild inertia is trivial for the same compact pro-seven argument as in that lemma. Thus we may omit all the nonresonant primes from the functor.

\begin{theorem}[Global equations for every tame resonance direction]\label{thm:73-multi-equations}
Let $R_Q$ represent the relaxed characteristic-zero deformation problem just defined. With $P=E[[x,T_1,\ldots,T_r]]$, the invariant coordinates $x,T_1,\ldots,T_r$ give a surjection $P\twoheadrightarrow R_Q$. For any lifts $h_i\in P$ of the trace functions $H_i$, its kernel is exactly $(T_i h_i:1\le i\le r)$; thus
\[
 {\quad R_Q\simeq P/(T_1h_1,\ldots,T_rh_r).\quad}
\]
Averaging the lifts under simultaneous sign reversal gives $h_i(x,-T_1,\ldots,-T_r)=h_i(x,T_1,\ldots,T_r)$. For these averaged lifts, each $h_i$ is a unit times $x-\phi_i(T_1,\ldots,T_r)$ for a series $\phi_i$ with zero constant and linear terms and invariant under simultaneous sign reversal. The result thus takes the form
\begin{equation}\label{eq:73-multi-ring}
 {\quad R_Q\simeq
 \frac{E[[x,T_1,\ldots,T_r]]}
 {(T_i(x-\phi_i(T_1,\ldots,T_r)):1\le i\le r)}.\quad}
\end{equation}
In particular there are no additional independent higher-order global relations, including mixed relations invisible on the individual one-prime slices. The result is uniform in arbitrary extra nonresonant tame primes.
\end{theorem}
\begin{proof}
We use the usual Schlessinger--Mazur representability argument \cite{Mazur89} on Artinian local $E$-algebras with their finite-dimensional $E$-topologies. For precision the absolute irreducibility of $V_0$ implies scalar endomorphisms over every Artinian lift by induction on its maximal ideal, so that gluing strict equivalence classes over fiber products is unique up to strict equivalence. The ordinary line is uniquely determined by the inertia element with distinct eigencharacters, and hence also glues. The determinant condition, including the weight parameter, and the tame inertia relations commute with fiber products. The tangent space is finite dimensional by Galois cohomological finiteness. These are the representability hypotheses for the complete Noetherian local universal ring $R_Q$. We choose compatible representatives on the Artinian quotients by lifting strict conjugations successively; the resulting representation over $R_Q$ is their inverse limit. Continuity on each quotient refers to its finite-dimensional $E$-topology, and continuity on the inverse limit to the resulting inverse-limit topology. No analytic convergence assertion for the formal variables over $E$ is used.

By Lemma~\ref{lem:73-multi-PT} the fixed-weight tangent has dimension $r$, with the $T_i$ differentials giving independent coordinates on it: on the ramified direction at $q_i$ the value is the upper-right inertia entry times the nonzero lower-left entry of $V_0(c)$ in the ordered CM basis. The weight tangent of the CM family supplies one further independent direction. The indicated $r+1$ functions consequently generate the cotangent space, giving the surjection from $P$. Let $I$ denote its kernel and $\mathfrak m$ the maximal ideal of $P$. It contains no nonzero linear terms. For arbitrary lifts $h_i$ of $H_i$ the local equations already give $J_0=(T_i h_i)_i\subset I$.

We prove $I=J_0$ by testing a minimal relation, rather than by an equation count. If equality fails, Nakayama gives a nonzero quotient $I/(J_0+\mathfrak m I)$. Choose an ideal $I'\subset I$ containing $J_0+\mathfrak m I$ with $I/I'$ one-dimensional over $E$. Such a subspace is an ideal because $\mathfrak m I\subset I'$. By Artin--Rees, for sufficiently large $n$ one has $I\cap\mathfrak m^n\subset\mathfrak m I$. Thus
\[
 A'=P/(I'+\mathfrak m^n)\twoheadrightarrow A=P/(I+\mathfrak m^n)
\]
is a small extension with nonzero one-dimensional kernel $J$, annihilated by the maximal ideal. The map $R_Q\to A$ provides a deformation $\rho_A$, with specified lifts of all the coordinates from $P$ to $A'$. Prescribe its determinant using the lifted $x$.

We check that there are local lifts over $A'$. At seven, lift the unramified ordinary quotient character and use the prescribed determinant to lift the other character. In the resulting rank-one coefficient module for upper triangular extensions the degree-two cohomology on $J$ vanishes, by the same inertia and local Tate duality computation as in Lemma~\ref{lem:73-multi-PT}. The coefficient exact sequence therefore lifts the extension class, and gives the prescribed ordinary line. At three and $37$ fix the finite inertia representation by a strict conjugation (averaging over its finite quotient). The Frobenius matrix can then be lifted in the appropriate coset of its centralizer; the centralizer is a finite-inertia invariant submodule, and averaging makes reduction onto it surjective. Correct the determinant by a scalar square root in $1+J$, leaving the inertia and the Frobenius relation intact. This works for any specified determinant lift from the weight family. Unramified local conditions at other nonresonant primes lift by lifting Frobenius with the prescribed determinant. The real condition lifts by the two eigenspace idempotents of complex conjugation.

At $q_i$, use the ordered eigenbasis of Frobenius for $\rho_A$, and write $\rho_A(\sigma_i)=1+n_iE_{12}$. The tame relation is $(a_i-q_i d_i)n_i=0$ for the lifted eigenvalues $a_i,d_i$ in $A$. Choose lifts $a_i',d_i'$ with the prescribed product and any lift $n_i'$ of $n_i$ to $A'$. The proposed local trace expression is $H_i'=(a_i'-q_i d_i')(a_i'-q_i^{-1}d_i')$; its second factor is a unit. The value of $T_i$ over $A$ is $n_i\rho_A(c)_{21}$ with the second factor a unit. Choose an arbitrary lift $u_i'$ of this unit entry. Both $H_i'$ and $n_i'u_i'$ lift the specified functions $H_i,T_i$ over $A$. All these lifted functions belong to the maximal ideal of $A'$, and products of two such lifts are independent of their choices in the small extension. Therefore
\[
 H_i' n_i'u_i'=h_iT_i=0\quad\hbox{in }A'.
\]
Cancelling the two unit factors gives $(a_i'-q_i d_i')n_i'=0$. This is exactly the required tame relation. The diagonal Frobenius and $1+n_i'E_{12}$ yield a continuous local lift: the pro-seven inertia acts by the nilpotent exponential and the Frobenius powers have compact closure, since the original eigenvalues are seven-adic units and nilpotent corrections have bounded powers. This explicitly handles all local obstructions without a smoothness assertion at the resonant primes.

Lemma~\ref{lem:73-multi-PT} now provides a global lift meeting the local conditions and prescribed weight. Its invariant coordinates $T_i$ may differ from the chosen lifts by elements of $J$. The same lemma identifies the fixed-weight tangent with the direct sum of the ramified local directions, on which the $T_i$ differentials are an isomorphism. Adjust the global lift by the unique corresponding tangent class tensored with $J$ to match all these coordinates. Representability then gives a map $R_Q\to A'$ whose composite with $P\to R_Q$ sends $x,T_i$ to their originally specified images. This would kill $I$ in $A'$, contradicting the nonzero kernel $J$. Thus $I=J_0$ for any choice of the lifts $h_i$.

For the symmetry, the CM self-twist by $\eta$ preserves this deformation problem: at seven and $37$ it is locally trivial, at three it preserves the finite inertia quotient, and at all extra primes the local ramification constraints are unchanged. Conjugate the twisted reduction by its fixed CM intertwiner. The resulting involution fixes $x,H_i$ and negates every $T_i$, since $F_i,\sigma_i\in G_D$ but $c\notin G_D$. Average the lifts $h_i$ with their transforms under simultaneous sign change in $P$ to obtain invariant lifts. At $T_1=\cdots=T_r=0$ the unique minimal deformation is the CM family by Lemma~\ref{lem:73-minimal-rigidity} and the small-extension uniqueness proof. Hence $h_i(x,0)$ equals the CM trace expression with simple zero at $x=0$ by Theorem~\ref{thm:73-all-resonance}. Its $x$ derivative is nonzero, and the linear $T$ coefficients are zero by invariance. The formal implicit function theorem gives the unit factor and the series $\phi_i$, unique for the chosen invariant lift $h_i$ and even under simultaneous sign change, with no linear terms. This proves \eqref{eq:73-multi-ring} and the asserted completeness of the relations.
\end{proof}

\begin{corollary}[A deformation-theoretic node without level raising]\label{cor:73-all-single}
If precisely one resonant prime is allowed, $R_Q\simeq E[[H,T]]/(HT)$; if none is allowed, $R_Q=E[[x]]$. The node assertion holds at every resonance of Theorem~\ref{thm:73-all-resonance} without using level raising. The weight map on its second component has the form $x=\phi(T)\in T^2E[[T^2]]$. The deformation argument alone does not show $\phi\ne0$ or automorphy; the comparison with the actual new Hida branch in Sections~\ref{sec:73-crossing-geometry}--\ref{sec:73-formal-RT} establishes both for this family.
\end{corollary}
\begin{proof}
For $r=1$, $H$ is a formal parameter transverse to $T$ because its weight derivative is nonzero. The equation $TH=0$ gives the node, and the symmetry gives the stated form of $\phi$. The old component and the residue field intersection are fixed by the construction. The case $r=0$ follows directly from Theorem~\ref{thm:73-multi-equations}. The last assertions use the actual finite torsion-free new Hecke branch when it is known, rather than a density assumption on general Galois deformations.
\end{proof}

\section{The completed ordinary Hecke algebra}\label{sec:73-crossing-geometry}
Fix any resonant prime $q$ at a weight $w\in7\Z_7$ and put $V_0=T_w[1/7]$. By Theorem~\ref{thm:73-all-resonance}, $q$ splits in $D$. Its Frobenius eigenvalues at $q$ are $q\lambda,\lambda$ for some $\lambda\ne0$. Enlarge $E$ if necessary so that the point is rational. At seven the ordinary line is distinguished by its residual inertia character, including at this nonclassical point.
\subsection{Fixed-weight tangents and CM traces}
\begin{lemma}[The relative tangent at an added prime]\label{lem:73-crossing-tangent}
Allow ramification at $q$ in the characteristic-zero fixed-weight ordinary deformation problem of Lemma~\ref{lem:73-minimal-rigidity}, retaining the other local conditions. Its tangent space has dimension at most one over $E$. Furthermore, for every such tangent $c$, the infinitesimal change in $\operatorname{tr}\rho(g)$ is zero for all $g\in G_D$.
\end{lemma}
\begin{proof}
Let $V=\operatorname{ad}^0(V_0)$. Restriction of a relative tangent class to inertia at $q$ gives an injection into
\[
 H^1(I_q,V)^{G_{\Q_q}/I_q}.
\]
Indeed the kernel consists of the minimal tangents and is zero by Lemma~\ref{lem:73-minimal-rigidity}. The representation $V_0$ is unramified at $q$ and its Frobenius ratio is $q$ or $q^{-1}$. For $q\ne7$ continuous homomorphisms from inertia to the additive $E$-vector space $V$ factor through the tame pro-seven quotient $\Z_7(1)$. Frobenius acts on that quotient by $q$, and its eigenvalues on $V$ are $1,q,q^{-1}$. They are distinct in characteristic zero. Thus the invariant space has dimension one; in a basis where Frobenius on $V_0$ is $\operatorname{diag}(q\lambda,\lambda)$, it is the off-diagonal $E_{12}$ direction.

For the trace statement choose a CM basis on $G_D$ in which $V_0$ is diagonal. Projection of the trace-zero cocycle to its diagonal entry is a continuous additive character $G_D\to E$, since $G_D$ acts trivially on diagonal endomorphisms. Its definition is unchanged by any coboundary. At each prime above seven the ordinary quotient and the fixed determinant force its restriction to inertia to vanish: at the second prime the two CM lines are exchanged by conjugation. Away from seven any additive $E$-valued character is unramified on inertia, by local class field theory (the pro-seven quotient of the local unit group is finite and $E$ is torsion-free). This also applies to $q$, although the full off-diagonal deformation may be ramified there. The diagonal character is therefore everywhere unramified, and is zero by class field theory over $D$. On $G_D$ the trace of an off-diagonal cocycle multiplied by the diagonal original matrix is zero. This proves the assertion. In particular the rational statement about the diagonal direction does not require $7\nmid q-1$; it should not be substituted for an analogous claim with finite coefficients at $q$.
\end{proof}

\subsection{The node and the simple congruence divisor}
We work with the full ordinary cuspidal Hecke algebra at tame level $N_0q$ on the fixed tame character $\xi$ (inflated trivially at $q$), including all old and new forms in this character space, localized at the residual eigensystem, and at the characteristic-zero point specified by the CM representation at $w$ and the $q$-old eigenvalue $U_q=\lambda$. The existence of a $q$-new point with this same eigensystem is Theorem~\ref{thm:73-horizontal-crossing}. To see that the specified $U_q$ agrees there, in the $q$-new representation the trace of Frobenius is $(q+1)U_q$ by the special local type; at the CM point the trace is $(q+1)\lambda$. Since $q+1\ne0$ in characteristic zero, equality of representations gives the asserted refinement. All finite tame diamond characters are fixed in this horizontal completion: even if their order is divisible by seven, the group algebra in characteristic zero is semisimple and distinct character values define different points. Write $x=W-w$ and let $A_q$ be the completed local Hecke algebra, after extension of the point's residue field to $E$. It is finite over $E[[x]]$. One can equivalently form it by first localizing and completing the weight algebra at $(W-w)$, and then taking the local factor of the finite Hecke algebra at the point. Use the images on the $q$-old and $q$-new spaces to define its two quotients $A_o,A_n$. These are reduced finite torsion-free algebras over the completed weight DVR: ordinary newform theory gives the generic semisimple algebra in characteristic zero, and the image algebras are finite torsion-free. Indeed the generic fibers are products of finite separable extensions of the weight fraction field, by ordinary control and newform theory (cf. \cite[Theorem~2.2.2, arXiv version]{EPW06}); for the $q$-old part the two stabilization roots are generically distinct. Under the flat weight completion and coefficient extension these generic fibers remain products of finite separable field extensions. Torsion-freeness then gives reducedness of the completed algebras. In particular the product of these two quotients detects every element of $A_q$.

\paragraph{Continuity on horizontal Artinian quotients.}
Let $\mathbb T$ denote the localized integral Hecke algebra just used (or either of its old/new image algebras). It is finite over $I_0$. If $A$ is a local Artinian $E$-algebra with maximal ideal $\mathfrak n$ and $\mathfrak n^m=0$, any local $E$-algebra map from the indicated horizontal completion to $A$ restricts to a map from $\mathbb T$ factoring through $\mathbb T/(W-w)^m\mathbb T$. Since $w\in7\Z_7$, the change of variable $x=W-w$ is an integral change of formal coordinates on $I_0$ and $I_0/(W-w)^m\simeq\Z_7[x]/(x^m)$. Consequently the quotient of $\mathbb T$ is a finite $\Z_7$-module. Its residual maximal-ideal topology coincides with its seven-adic topology (the quotient modulo seven is Artinian local), and any $\Z_7$-linear map from it to the finite-dimensional $E$-space $A$ is continuous, as is seen using a finite set of module generators. This proves continuity of the composite from $\mathbb T$ to $A$, and of the weight specialization $W\mapsto w+x_A$ itself. In particular, base change of the continuous integral Hecke representation along these maps produces continuous Galois representations. The same argument applies to the CM family, and compatibility over Artinian quotients is sufficient for the formal deformation comparison.

\begin{theorem}[Unique new branch, node, and even weight ramification]\label{thm:73-crossing-node}
For every crossing just specified,
\[
 A_o\simeq E[[x]],\qquad A_n\simeq E[[t]],\qquad
 {\ A_q\simeq E[[u,t]]/(ut).\ }
\]
The first quotient in the last presentation is the old branch ($t=0$), the second the new branch ($u=0$). Under the description as a fiber product the weight map is
\[
 x\longmapsto (u,\Phi(t)),\qquad
 0\ne\Phi(t)\in t^2 E[[t^2]].
\]
Thus there is exactly one $q$-new formal branch through the indicated point, its weight map has finite even ramification index $e_q=\operatorname{ord}_t\Phi(t)\ge2$, and the old/new intersection is reduced of length one over $E$. In particular the simple zero of the level-raising expression in weight space is not a claim of an unramified new weight branch.
\end{theorem}
\begin{proof}
We compare the two Hecke quotients with the two quotients of the deformation ring, keeping the maps throughout. Write $R=R_{\{q\}}$ and take $g=c$ in the definition of $T$. Corollary~\ref{cor:73-all-single} gives
\[
 R=E[[H,T]]/(HT),\qquad R/(T)=E[[H]],\qquad R/(H)=E[[T]].
\]
We first construct the natural map $\iota:R\to A_q$. Residual absolute irreducibility gives a representation over the localized algebra of good traces, which we extend to the full algebra. The ordinary quotient at seven is distinguished and its Frobenius eigenvalue is $U_7$ \cite[Proposition~2.3.5 and Section~2.4]{EPW06}. The finite inertia relations at $3,37$ follow from Section~\ref{sec:73-separated} on the integral lattice, or by specialization at the dense classical points. The determinant is the prescribed weight character. Fix an identification of the specialization with $V_0$. Any two such identifications differ by a scalar and hence give the same strict class. Applying representability on the quotients $A_q/\mathfrak m_{A_q}^j$ and taking the inverse limit gives $\iota$.

On the old side, Theorem~\ref{thm:73-denom} gives the minimal algebra $I_0$. The old Hecke polynomial at $x=0$ has distinct roots $\lambda,q\lambda$ over $E$. Hensel lifting selects just one root at the specified refinement, so $A_o=E[[x]]$. Inertia is trivial, and $H$ restricts to the CM level-raising expression with nonzero derivative by Theorem~\ref{thm:73-all-resonance}. Thus $R/(T)\to A_o$ is an isomorphism.

On the new side, local compatibility at the classical specializations gives the identities
\[
 \operatorname{tr}\rho(F)=(q+1)U_q,\qquad
 \det\rho(F)=qU_q^2 .
\]
Indeed the two Frobenius eigenvalues on a special representation are $qU_q,U_q$ in the arithmetic convention. The identities hold in the integral new image algebra by density and reducedness, and therefore in its horizontal completion. In particular $H$ vanishes in $A_n$. We claim that
\[
                 R/(H)=E[[T]]\longrightarrow A_n
\]
is surjective. It suffices to check injectivity on $E$-valued tangent spaces. If a tangent induces the constant deformation, its weight derivative is zero and so are all derivatives of good traces and of $U_7$ by the uniqueness of the ordinary quotient. At $3$ the operator $U_3$ vanishes. At $37$ the projector onto inertia invariants is the average over the fixed finite quotient, so the Frobenius eigenvalue $U_{37}$ on that line is determined under base change. At $q$ the first displayed identity recovers $U_q$ since $q+1$ is invertible in $E$, even when $q\equiv-1\bmod7$. These operators, together with the weight algebra and fixed diamonds, topologically generate $A_n$. Thus the tangent is zero. Dualizing gives surjectivity on cotangent spaces, hence on the complete local rings by successive approximation.

Theorem~\ref{thm:73-horizontal-crossing} ensures that $A_n$ is nonzero. It is finite torsion-free over $E[[x]]$, so it has dimension one. Every nonzero ideal of $E[[T]]$ has zero-dimensional quotient, proving that $R/(H)\to A_n$ is an isomorphism. In particular the weight series on this branch is nonzero. The self-twist on $R$ fixes $x,H$ and negates $T$, hence the series is even. This argument transports parity through the quotient isomorphism without requiring a separate twist construction on the Hecke algebra.

Finally $A_q$ injects into $A_o\times A_n$ and its image lies in the fiber product over the common residue field $E$. The composite
\[
 R\xrightarrow{\ \iota\ } A_q \lhook\joinrel\longrightarrow
 A_o\times_E A_n
\]
is the canonical isomorphism $R\simeq R/(T)\times_E R/(H)$ followed by the two quotient isomorphisms just proved. The first arrow is injective because the composite is injective. The second is surjective because the composite is surjective. Since the second arrow is also injective, both arrows are isomorphisms. Taking $u=x$ on the old factor and $t=T$ on the new factor gives the stated weight map. The intersection has ring $R/(H,T)=E$, including its scheme structure.

\end{proof}

\begin{corollary}[Exact order of the branch congruence ideal]\label{cor:73-crossing-congruence}
Let $B=E[[t]]$ be the completed coefficient ring of the unique new branch at a crossing of Theorem~\ref{thm:73-crossing-node}. Define the \emph{branch congruence ideal} in $B$ by
\[
 \mathfrak c_{\rm br}:=\operatorname{im}\bigl(\operatorname{Ann}_{A_q}\ker(A_q\to B)\longrightarrow B\bigr).
\]
This uses the full old-and-new algebra at tame level $N_0q$, before extending the weight coefficients to $B$. Then
\[
 \mathfrak c_{\rm br}=(t),\qquad (W-w)B=(t^{e_q}),\quad e_q\ge2\text{ even}.
\]
The analogous branch congruence ideal on the old stabilization is $(u)$ in $E[[u]]$; the minimal-level CM congruence ideal is the unit ideal. For the finite extension $E[[x]]\subset B$ we have $\operatorname{Norm}_{B/E[[x]]}(\mathfrak c_{\rm br})=(x)$.
\end{corollary}
\begin{proof}
For the projection from the fiber product to $B=E[[t]]$, the kernel consists of pairs $(uf(u),0)$. Its annihilator is exactly the set of pairs $(0,tg(t))$, with image $(t)$. The other projection gives $(u)$ by the same calculation. This measures the intersection of the two geometric components; the ideal defined by the same branch-projection rule within $A_n$ alone is the unit ideal because $A_n\simeq B$. The old-side calculation is consistent with Diamond \cite[Theorem~6A]{Diamond89}; the new-side statement uses the identified node. The weight equation follows from Theorem~\ref{thm:73-crossing-node}. Finally the residue field extension in $E[[x]]\subset E[[t]]$ is trivial, so the norm of the maximal ideal of $B$ is $(x)$, independently of the even ramification index. The congruence ideal of the eigencharacter after extending the weight coefficients is a different invariant, calculated in Corollary~\ref{cor:73-eigencongruence} below.
\end{proof}

\section{Horizontal \texorpdfstring{$R=T$}{R=T} and fixed-weight deformations}\label{sec:73-formal-RT}
Fix any resonant prime $q$ at a weight $w\in7\Z_7$. Retain $A_q$ and its two branches from Section~\ref{sec:73-crossing-geometry}, and the functor $\mathcal D_q$ and coordinates $H,T$ from Section~\ref{sec:73-multiresonance}, with a fixed choice of $g\notin G_D$ as in the local calculation. The Galois representation over $A_q$ defines a natural map from the Hecke functor to $\mathcal D_q$ on Artinian quotients; continuity was checked in Section~\ref{sec:73-crossing-geometry}. We now identify this map precisely.

\begin{theorem}[Horizontal $R=T$ and representability by the node]\label{thm:73-horizontal-RT}
The full functor $\mathcal D_q$ is naturally represented by the completed ordinary Hecke algebra $A_q$ at the chosen crossing. More precisely the invariant coordinates above give natural bijections
\[
 {\quad\mathcal D_q(A)\ \simeq\ \{(h,z)\in\mathfrak n\times\mathfrak n:hz=0\}\quad}
\]
for every local Artinian $E$-algebra $A$. Equivalently its representing ring, with the specified local conditions, is
\[
                     R_q^{\mathrm{ord},\mathrm{hor}}\simeq
                     E[[H,T]]/(HT)\simeq A_q.
\]
The unramified (CM) subfunctor is exactly $T=0$ and the closure of the new branch is exactly $H=0$. There are no additional nonautomorphic infinitesimal deformations with these local conditions, including on nonreduced rings.
\end{theorem}
\begin{proof}
For $g=c$, the natural map $\iota$ constructed in Theorem~\ref{thm:73-crossing-node} is the isomorphism induced by the Hecke representation on the full universal ring. In particular it is compatible with the maps on all Artinian quotients. For any other $g\notin G_D$ write $T_g=\operatorname{tr}((\rho(\sigma)-1)\rho(g))$. Both $T_g$ and $T_c$ vanish on the old factor. On the new factor Lemma~\ref{lem:73-tame-equation} expresses them as the same inertia entry times the respective lower-left entries of $\rho(g)$ and $\rho(c)$, which are units. Thus $T_g$ is again a parameter on the new factor. It follows that $H,T_g$ give the presentation displayed above. A local homomorphism to $A$ is determined by their two images, subject only to their product being zero. This proves the functorial bijection. The tame equation identifies $T_g=0$ with unramifiedness. The closed condition $H=0$ includes the intersection point and does not force nonzero inertia over an arbitrary coefficient ring.

\end{proof}

\subsection{The entire fixed-weight deformation ring and a cubic obstruction test}
Twisting by $\eta$ and using the fixed intertwiner at the CM point preserves $\mathcal D_q$. It fixes $H$ and sends $T$ to $-T$ (the elements $F,\sigma$ lie in $G_D$ and $g$ does not). Consequently the weight parameter in the presentation of Theorem~\ref{thm:73-horizontal-RT} has the exact form
\[
 x=f(H)+\phi(T),\qquad f\in HE[[H]],\quad f'(0)\ne0,
 \qquad 0\ne\phi\in T^2E[[T^2]].
\]
The constant terms are zero; the assertion follows by restricting to the two branches of the fiber product, and the parity follows from the twisting involution. Write $e_q=\operatorname{ord}_T\phi(T)$. This equals the weight ramification index previously defined using any new-branch uniformizer.

\begin{corollary}[Exact fixed-weight deformation scheme]\label{cor:73-fixed-weight-ring}
The unrestricted-at-$q$ fixed-weight ordinary deformation functor at $w$ has representing algebra
\[
 {\quad R_q^{\mathrm{ord},\mathrm{hor}}/(x)
             \simeq E[[T]]/(T^{e_q+1}).\quad}
\]
Its subfunctor on the closed new branch has algebra $E[[T]]/(T^{e_q})$. In particular the full fixed-weight deformation ring has length $e_q+1$, an odd integer at least three; the new-branch fixed-weight fiber has length $e_q$. The unramified fixed-weight subfunctor has algebra $E$.
\end{corollary}
\begin{proof}
Eliminate $H$ using the weight relation: $H=f^{-1}(-\phi(T))$, since $f'(0)\ne0$. Substitution in $HT=0$ gives the ideal generated by $Tf^{-1}(-\phi(T))$, associated to $T\phi(T)$ because the inverse series has nonzero linear term. This is $(T^{e_q+1})$. For the new branch impose $H=0$, giving $(\phi(T))=(T^{e_q})$. The last assertion follows by imposing $T=0$ and $x=0$.
\end{proof}

\begin{theorem}[An exact second-order criterion for quadratic weight ramification]\label{thm:73-cubic-obstruction}
Let $c$ be a nonzero fixed-weight tangent class of $\mathcal D_q$ at $V_0$, and let $\rho_3$ be any fixed-weight lift of this tangent to $E[\epsilon]/(\epsilon^3)$. Such lifts always exist. Define $h_2\in E$ by
\[
                  H(\rho_3)=h_2\epsilon^2.
\]
The scalar $h_2$ depends on the tangent but not on the choice of its second-order lift. If $a$ is the coefficient of $\epsilon$ in $T(\rho_3)$, then $a\ne0$ and
\[
         h_2=-\frac{[T^2]\phi(T)}{f'(0)}a^2.
\]
The following are equivalent:
\begin{enumerate}
\item $e_q=2$;
\item $h_2\ne0$;
\item the given nonzero fixed-weight tangent cannot lift to $E[\epsilon]/(\epsilon^4)$ with the same fixed weight and local conditions.
\end{enumerate}
If $h_2=0$, every second-order lift extends to order three and $e_q\ge4$. More generally the largest integer $n$ for which a nonzero tangent admits a fixed-weight lift to $E[\epsilon]/(\epsilon^n)$ is precisely $e_q+1$.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:73-fixed-weight-ring}, every nonzero tangent is represented by $T\mapsto a\epsilon$ with $a\ne0$. Because $e_q\ge2$, this extends to $E[\epsilon]/(\epsilon^3)$, with arbitrary coefficient of $\epsilon^2$. At fixed weight, the relation $H=f^{-1}(-\phi(T))$ gives exactly the asserted scalar, independently of the second-order coefficient of $T$. Parity and the nonzero weight series give $e_q=2$ if and only if $[T^2]\phi(T)\ne0$. By Lemma~\ref{lem:73-tame-equation}, extension to $E[\epsilon]/(\epsilon^4)$ requires $HT=0$ there, whose coefficient of $\epsilon^3$ is $h_2a$. If this vanishes, then $e_q\ge4$ and the explicit fixed-weight algebra shows that every second-order lift extends. Finally for any $T=a\epsilon+\cdots$ in $E[\epsilon]/(\epsilon^n)$ its $(e_q+1)$st power is zero exactly when $n\le e_q+1$, because $a\in E^\times$. This proves the last assertion.
\end{proof}

There is a Galois-cochain form of the test, which avoids computing the whole new Hecke branch. Choose a representative of a second-order fixed-weight lift and write
\[
 \rho_3(s)=(1+\epsilon c(s)+\epsilon^2 d(s))V_0(s),\qquad s\in G.
\]
Then $c$ is trace zero, and for the conjugation action of $G$ on endomorphisms the precise equations are
\begin{align*}
 d(st)&=d(s)+s\cdot d(t)+c(s)(s\cdot c(t)),\\
 \operatorname{tr}d(s)&=\tfrac12\operatorname{tr}(c(s)^2).
\end{align*}
The first is multiplicativity modulo $\epsilon^3$; the second is the fixed determinant condition. With $k(s)=d(s)-c(s)^2/2$, the equation is equivalently the trace-zero quadratic cochain equation
\[
 (dk)(s,t)=-\tfrac12[c(s),s\cdot c(t)].
\]
These cochains must also satisfy the ordinary, tame and determinant conditions specified in $\mathcal D_q$; solving the unconstrained global cochain equation alone is not enough. Existence of a solution with the local conditions follows here from the fixed-weight deformation algebra. By Lemma~\ref{lem:73-crossing-tangent}, the first trace derivative at $F$ is zero. Since the determinant is exactly fixed, the trace expression defining $H$ gives
\[
 h_2=2\operatorname{tr}V_0(F)\operatorname{tr}\big(d(F)V_0(F)\big),
 \qquad \operatorname{tr}V_0(F)=(q+1)\lambda\ne0.
\]
Thus the single gauge-independent nonvanishing test
\[
                 {\quad\operatorname{tr}(d(F)V_0(F))\ne0\quad}
\]
is necessary and sufficient for exact quadratic ramification. Invariance refers to the complete trace coefficient under strict equivalence of lifts, not to the individual matrix entries of $d$. In particular no first-order derivative, nor just the simplicity of the CM weight equation, can decide the test. 
\subsection{A finite residue test for quadratic ramification}
Let $q$ be admissible and put
\[
 K_-=\Q(\sqrt{-259}),\qquad K_+=\Q(\sqrt{777}),\qquad
 u=223+8\sqrt{777}.
\]
The two fields are cut out by $\kappa$ and $\nu=\eta\kappa$, respectively. The prime $q$ splits in both, since $\kappa(q)=\eta(q)=1$. Choose a non-seventh power $g_0\in\F_q^\times$ and let $\ell:\F_q^\times\to\F_7$ be the additive logarithm modulo seven normalized by $\ell(g_0)=1$. Equivalently $\ell(s)=j$ when $s^{(q-1)/7}=g_0^{j(q-1)/7}$ in $\F_q^\times$.

For each sign suppose that there is an algebraic integer $\beta_\pm$ in $K_\pm$ of norm $q^{m_\pm}$ with $m_\pm>0$ prime to seven and trace $s_\pm$ prime to $q$. Its ideal is a power of just one prime over $q$, since divisibility by both would force $q\mid s_\pm$. Define
\[
 r_\pm=m_\pm^{-1}\ell(s_\pm)\in\F_7,\qquad
 \Delta_q=r_+^2-r_-^2 .
\]
Changing $g_0$ multiplies $\Delta_q$ by a nonzero square. We use only its nonvanishing.
\begin{theorem}[Seventh-power residue criterion]\label{thm:explicit-two}
With these data, suppose that
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $u$ is a seventh power modulo a prime of $K_+$ over $q$,
\item some generator $\alpha$ of a prime of $D$ above $q$ has trace $s_D$ with $\ell(s_D)=0$,
\item $\Delta_q\ne0$.
\end{enumerate}
Then $e_q=2$ at each of the two weights for $q$.

\end{theorem}
\begin{proof}
Fix either weight. We work over $\Q_7$, where both CM characters take values. The one-prime deformation presentation and the criterion of Theorem~\ref{thm:73-cubic-obstruction} are defined over this field. Extending coefficients preserves the order of a nonzero weight series. We will show that, with a suitable normalization, the reduction of the second-order trace divided by $\lambda$ is $\Delta_q$.

\smallskip\noindent\emph{An integral first derivative.}
Use the induced lattice with complex conjugation acting by the exchange matrix, ordering the lines so that $V_0(F)=\lambda\,\mathrm{diag}(q,1)$. Choose $F$ lifting the image of the uniformizer $q$ by local reciprocity with arithmetic Frobenius convention. Choose $\sigma$ in inertia mapping in the local abelianization to the reciprocity image of a unit lifting $g_0$. Local reciprocity identifies the pro-seven part of the abelianized inertia image with the seven-primary quotient of $\F_q^\times$. The map from pro-seven tame inertia is reduction modulo $(q-1)$ on $\Z_7(1)$, so $\sigma$ projects to a topological generator. In particular these choices work at both weights.

Take a nonzero fixed-weight tangent and use $C$ for its cocycle, to distinguish it from complex conjugation. It may be taken off-diagonal. Indeed the diagonal projection is a cocycle in $\Q_7(\eta)$, unramified at $q$ by the tame equation, with minimal conditions everywhere else, hence cohomologically zero. Equivalently the off-diagonal projection preserves the ordinary tangent condition and has the same nonzero inertia. At seven choose an inertia element with distinct residual diagonal characters and conjugate infinitesimally to make $C$ zero there by an off-diagonal coboundary. The ordinary line is then the original coordinate line since it is an eigenline of this element. In particular the forbidden off-diagonal entry vanishes on the entire decomposition group at seven. By compactness we can scale $C$ so that all its values are integral and some entry is a unit. Its reduction cannot be a coboundary, since an off-diagonal coboundary vanishing at the chosen inertia element is zero. If $C(\sigma)$ reduced to zero, this would give a nonzero minimal residual tangent, contrary to Lemma~\ref{lem:73-minimal-rigidity}. Here the finite inertia conditions descend under reduction by averaging, and the ordinary line is already fixed. At $q$ the first-order inertia value is in the $E_{12}$ direction by Lemma~\ref{lem:73-crossing-tangent}. The tame equation now allows a unit rescaling to give $C(\sigma)=E_{12}$.

\smallskip\noindent\emph{Two residual characters.}
Write
\[
 \overline C=A(E_{12}-E_{21})+B(E_{12}+E_{21}).
\]
The actions on these lines are $\kappa$ and $\nu=\eta\kappa$, respectively, since complex conjugation exchanges the lines of the induced representation and $\kappa$ is odd. Consequently $A,B$ restrict to additive characters on the absolute Galois groups of
$K_-=\Q(\sqrt{-259})$ and $K_+=\Q(\sqrt{777})$, respectively, anti-invariant under the quadratic involutions. The prime $q$ splits in both fields and both characters take value $1/2$ on $\sigma$. They are unramified away from $7,q$ over their fields, since inertia at the other bad primes acts through finite groups of order prime to seven on the first-order representation.

First $B$ is unramified at seven over $K_+$. Since $N(u)=1$, condition (i) holds at both primes over $q$. At these places a character of order dividing seven kills principal units and seventh powers of residue units. There is no contribution at infinity, since the target has odd order. Global reciprocity applied to $u$ therefore shows that $B$ kills the local reciprocity image of $u$ at the unique place over seven. In $K_{+,7}$ the element $\pi=\sqrt{777}$ is a uniformizer. The logarithm identifies principal units with $\pi\Ocal_{K_{+,7}}$ since $1/2>1/6$. The negative eigenspace of this lattice is $\Z_7\pi$, and $\log_7 u$ generates it. Indeed $-u\equiv1-8\pi\bmod\pi^2$ and the same linear term survives in the logarithm. Anti-invariance kills the positive eigenspace, and the residue units have order prime to seven. This proves the assertion. In particular $B$ vanishes on inertia over $\Q_7$ after passage to the quadratic kernel. On the common inertia kernel of $\kappa$ and $\nu$ at seven (they agree locally), the forbidden off-diagonal entry of $\overline C$ vanishes by ordinarity. This forces $A$ to vanish there too, proving unramifiedness over $K_-$.

For clarity, let $L$ be either quadratic field and $\chi$ the corresponding additive character. Identify the selected completion at a prime $P\mid q$ with $\Q_q$ using our decomposition group. The character on local units sends $z$ to $\ell(\bar z)\chi(\sigma)$ by our choice of $\sigma$. If $(\beta)=P^m$ with norm $q^m$, put $s=\operatorname{Tr}_{L/\Q}\beta$. Then
\[
                  m\chi(F)=2\ell(s)\chi(\sigma).
\]
Let $\beta'$ denote the nontrivial quadratic conjugate of $\beta$ in $L$ (also when $L$ is real). At $P$ the unit part $\beta/q^m=1/\beta'$ reduces to $s^{-1}$, and at the conjugate place $\beta$ reduces to $s$. Here the Frobenius and inertia classes are the same local reciprocity classes for both fields, since each selected completion has degree one. The two unit contributions to global reciprocity are each $-\ell(s)\chi(\sigma)$ by anti-invariance. We may conjugate the chosen generator to select $P$. As $A(\sigma)=B(\sigma)=1/2$, this gives $A(F)=r_-$ and $B(F)=r_+$. Writing $C(F)=bE_{12}+aE_{21}$ gives
\[
 \bar b=r_-+r_+,\qquad \bar a=r_+-r_-,\qquad \overline{ab}=\Delta_q .
\]
The normalization $C(\sigma)=E_{12}$ in the ordered basis is made afresh at each weight, so this computation applies to either sign.

\smallskip\noindent\emph{The possible denominator in degree two.}
Choose a second-order lift with this first derivative by Theorem~\ref{thm:73-cubic-obstruction}, aligning the ordinary line by a conjugation of order two. Write $k=d-C^2/2$ as above. We do not assume $d$ integral. The upper diagonal entry $k_{11}$ modulo $\Z_7$ on $G_D$ is an additive character with values in $\Q_7/\Z_7$, because the commutator in its coboundary is integral and $G_D$ acts trivially on diagonal entries. Its image is finite by compactness. It is unramified outside the primes over $q$. At both places over seven this follows from the ordinary condition at the selected place and anti-invariance. More explicitly, the diagonal projection of $k$ modulo the integral lattice is a cocycle on $G_\Q$ with action $\eta$, and on inertia at seven the diagonal characters are fixed and $C$ is strictly triangular. At $3,37$ the projected character on $G_D$ factors on inertia through a finite group of order prime to seven. Denote the resulting character of $G_D$ by $\chi_D$. For $s\in G_D$ and complex conjugation $c$ the cocycle law gives $\chi_D(csc^{-1})=-\chi_D(s)$, since the two terms involving the value at $c$ cancel.

Apply global reciprocity over $D$ to $\alpha$ or its conjugate generating the selected prime. Write $\theta_D$ for the character on $\F_q^\times$ induced by $\chi_D$ on local units via reciprocity. It exists because principal units are pro-$q$. The same two local unit calculations as above now give
\[
       k_{11}(F)\bmod\Z_7=\chi_D(F)=2\theta_D(s_D)
                   \quad\text{in }\Q_7/\Z_7 .
\]
We do not assume that seven kills $\theta_D$. However, condition (ii) says $s_D=z^7$ in $\F_q^\times$, and hence
\[
 \frac{q-1}{7}\theta_D(s_D)=(q-1)\theta_D(z)=0.
\]
Thus $(q-1)k_{11}(F)\in7\Z_7$. This is the only denominator bound needed. Since $k$ is trace zero and $C(F)^2=ab\,\mathrm{id}$, it follows that
\[
 \lambda^{-1}\operatorname{tr}(d(F)V_0(F))
    =(q-1)k_{11}(F)+\tfrac{q+1}{2}ab
    \equiv \Delta_q\pmod7 .
\]
The last congruence holds in $\Z_7$, and its right-hand side is nonzero by (iii). Since $\lambda$ is a unit, Theorem~\ref{thm:73-cubic-obstruction} proves the claim.
\end{proof}

\begin{corollary}[Six explicit primes]\label{cor:six-primes}
At both weights of each prime in the table, $e_q=2$. The full and special fixed-weight rings are $E[[T]]/(T^3)$ and $E[[T]]/(T^2)$, respectively.
\[
\begin{array}{r|rrrrrr}
q&24571&62539&63421&72661&74551&132049\\ \hline
g_0&7&2&2&11&11&26\\
r_-&2&0&1&6&0&5\\
r_+&0&1&4&0&2&6\\
\Delta_q&3&1&1&6&4&4
\end{array}
\]
\end{corollary}
\begin{proof}
For $24571$ take $\alpha=(1+181\sqrt{-3})/2$, $\beta_-=(303+5\sqrt{-259})/2$ and $\beta_+=(125942+4160\sqrt{777})/2$. Their norms are $q,q,q^2$, respectively. The trace of $\alpha$ is one and $(\alpha/\alpha^c)^6\equiv36\bmod49$ in our embedding. The root $11322$ of $777$ modulo $q$ gives $(223+8\cdot11322)^{(q-1)/7}\equiv1\bmod q$. The two trace logarithms are $2,0$. Thus the normalized coefficient reduces to $-4$ modulo seven. Appendix~\ref{app:arithmetic} supplies the generators and exact modular checks for all six columns. Apply Theorem~\ref{thm:explicit-two} and Corollary~\ref{cor:73-fixed-weight-ring}.
\end{proof}

\subsection{Stability under additional nonresonant primes}
\begin{theorem}[No hidden characteristic-zero tame directions]\label{thm:73-no-hidden-primes}
Let $\mathcal P$ be any finite set of additional rational primes outside $3,7,37,q$, at which $V_0$ is unramified. Suppose for every $l\in\mathcal P$ that $l$ is not an eigenvalue of conjugation by $V_0(\mathrm{Fr}_l)$ on $\operatorname{End}_E(V_0)$. Allow arbitrary ramification at $\mathcal P$ in the definition of $\mathcal D_q$. This does not change the deformation functor on any Artinian $E$-algebra. In particular its universal horizontal ring is still the node and its fixed-weight ring is still the algebra of Corollary~\ref{cor:73-fixed-weight-ring}.

For an admissible prime $l\ne q$ as in Section~\ref{sec:73-crossings}, the nonresonance condition is equivalent to $w\notin\{w_{l,+},w_{l,-}\}$. Consequently, among any finite set of further tame primes outside the original level and seven, at most one can create an additional potentially nontrivial tame direction at the fixed CM crossing $w$. If $w$ is algebraic over $\Q$, none can. With the additional transcendence input this exclusion holds at every crossing by Section~\ref{sec:double-resonance}.
\end{theorem}
\begin{proof}
At an added prime $l$, the inertia action of a deformation again factors through the pro-seven tame quotient by the compact subgroup argument of Lemma~\ref{lem:73-tame-equation}. For its logarithm $N_l$ the relation is $(\operatorname{Ad}(\rho_A(\mathrm{Fr}_l))-l)N_l=0$. The indicated endomorphism of the free module $M_2(A)$ has invertible reduction over $E$, hence is invertible over $A$, even if the Frobenius matrix has repeated eigenvalues. Therefore $N_l=0$ and inertia is trivial. The representations factor through the original global quotient, proving equality of the functors, not merely of their tangent dimensions. For admissible primes, the eigenvalues of conjugation are $1,1,r,r^{-1}$ (with multiplicities), where $r$ is the CM Frobenius ratio; resonance is equivalent to $r=l$ or $l^{-1}$. This is precisely the level-raising equation solved in Lemma~\ref{lem:73-crossing-roots}. The bounds on simultaneous resonance follow from Theorem~\ref{thm:73-all-resonance}. The argument makes no assertion about the Hecke refinement at a nonresonant prime with repeated Frobenius eigenvalues.
\end{proof}

\section{CM restriction, the exact reducibility ideal, and horizontal adjoint deformation modules}\label{sec:73-trace-adjoint}
We determine the scheme-theoretic information lost by restricting traces to the CM quadratic field and the precise contribution of the CM intersection to fixed-weight adjoint deformation cohomology. The trace subalgebra is defined from the actual universal representation, not an independently defined universal pseudodeformation ring.

\subsection{Restriction of traces and the exact quadratic reducibility divisor}
Keep the notation of Section~\ref{sec:73-formal-RT}. In the invariant trace coordinate $T$ there, choose $g=c$, an actual complex conjugation. This is possible because $D$ is imaginary quadratic. We continue to denote the coordinate by $T$; the proof of Theorem~\ref{thm:73-horizontal-RT} applies unchanged to this choice. Write
\[
 \mathscr A=E[[H,T]]/(HT),\qquad \mathscr B=E[[T]],\qquad \mathscr C=E[[x]],
 \qquad x=f(H)+\phi(T),
\]
where $f'(0)\ne0$, $\phi(T)=\Psi(T^2)$, and $\Psi(Z)\in ZE[[Z]]$ is nonzero. Put $e=e_q=2d$ with $d=\operatorname{ord}_Z\Psi(Z)\ge1$. Let $\rho$ be the universal horizontal representation, understood on Artinian quotients and then on their inverse limit. The involution $\tau$ induced by the CM self-twist fixes $H,x$ and sends $T$ to $-T$. Set $Z=T^2$. Let $\mathscr P$ denote the closed $E$-subalgebra of $\mathscr A$ generated by $\operatorname{tr}\rho(s)$ for $s\in G_D$ (with closure in the maximal-ideal topology). This definition concerns the traces of the particular universal horizontal representation, not all pseudorepresentations of $G_D$. The self-twist invariant-ring mechanism has the precedent \cite[Theorem~A.2.1]{CastellaWE22}; for the general reducibility-ideal formalism see \cite[Section~1.5]{BellaicheChenevier09}.

\begin{theorem}[Exact CM restriction trace algebra]\label{thm:73-restriction-trace}
With these conventions,
\[
 {\quad \mathscr P=\mathscr A^\tau\simeq E[[H,Z]]/(HZ),\qquad Z=T^2.\quad}
\]
The invariant ring on the new branch is $E[[Z]]\subset \mathscr B$, and the weight map there is $x=\Psi(Z)$. The restriction-trace fixed-weight schemes, on the entire node and on its closed new component respectively, have rings
\[
 \mathscr P/(x)\simeq E[[Z]]/(Z^{d+1}),\qquad
 \mathscr P/(H,x)\simeq E[[Z]]/(Z^d).
\]
In particular the new restriction-trace branch has weight ramification $d=e_q/2$. The ordinary new branch is a totally ramified double cover of this trace branch, regardless of the value of $e_q$.
\end{theorem}
\begin{proof}
The traces on $G_D$ are invariant under the CM self-twist, so $\mathscr P\subseteq \mathscr A^\tau$. The fiber-product description of the node shows directly that the invariant subalgebra consists of a series in $H$ on the old component and an even series in $T$ on the new component, with the same constant term. It is $E[[H,Z]]/(HZ)$. It remains to see that both generators are actually traces or expressions in traces on $G_D$.

Since $F\in G_D$, its determinant equals $((\operatorname{tr}\rho(F))^2-\operatorname{tr}\rho(F^2))/2$. Hence $H\in\mathscr P$. Oddness and $c^2=1$ give $\operatorname{tr}\rho(c)=0$, $\det\rho(c)=-1$ on every Artinian quotient: the two idempotent eigenspaces of $c$ lift its two original eigenlines. Inertia at $q$ has determinant one. Consequently $T=\operatorname{tr}\rho(\sigma c)$ and the elementary identity $\operatorname{tr}M^2=(\operatorname{tr}M)^2-2\det M$ gives the exact equality
\begin{equation}\label{eq:73-square-trace}
             T^2=\operatorname{tr}\rho(\sigma c\sigma c)-2.
\end{equation}
Both $\sigma$ and $c\sigma c$ are in $G_D$, so $Z\in\mathscr P$. This proves the asserted equality by completeness. The weight map on the invariant ring is $x=f(H)+\Psi(Z)$; eliminate $H$ using $f^{-1}$ and the relation $HZ=0$, just as in Corollary~\ref{cor:73-fixed-weight-ring}. The resulting ideal is $(Z\Psi(Z))=(Z^{d+1})$. Imposing $H=0$ gives $(Z^d)$. Finally $E[[T]]$ is free of rank two over $E[[T^2]]$, with basis $1,T$, proving the last statement. No density argument on reduced points was used to establish the trace identity on nilpotent coefficients.
\end{proof}

\begin{theorem}[The exact reducibility ideal and the distinction between traces and representations]\label{thm:73-reducibility}
Let $B$ be any local Artinian $E$-algebra with residue field $E$ and let $\lambda:\mathscr P\to B$ be local. The specialized trace of $G_D$ is the sum of two continuous characters lifting the two CM characters if and only if $\lambda(Z)=0$. Thus its reducibility ideal in $\mathscr P$ is exactly $(Z)$, and its pullback to $\mathscr A$ is exactly $(T^2)$.

For an actual horizontal deformation $\rho_B$ corresponding to $\mathscr A\to B$, the restriction to $G_D$ admits a $G_D$-stable rank-one direct summand if and only if $T(\rho_B)=0$. In that case it is the split restriction of the CM deformation. In particular on the new branch, the trace becomes reducible modulo $T^2$ whereas the representation modulo $T^2$ itself is not reducible in this sense. The order of the trace reducibility divisor on the new branch is two, independently of the even weight ramification and distinct from the order-one old/new congruence divisor.
\end{theorem}
\begin{proof}
Suppose the specialized trace is $\chi_1+\chi_2$ with the specified residual characters. At the split prime $q$ each character reduces to an unramified character. On inertia its image lies in $1+\mathfrak m_B$, and the compact subgroup and tame quotient argument of Lemma~\ref{lem:73-tame-equation} applies to each one-dimensional character. Because a character is abelian and $F$ acts on the tame pro-seven inertia quotient by $q$, its value on $\sigma$ has $(q-1)$st power one. The group $1+\mathfrak m_B$ has no nontrivial finite-order elements (use its finite logarithm in characteristic zero). Thus $\chi_i(\sigma)=1$. The same argument applies at the conjugate prime to $c\sigma c\in G_D$. By \eqref{eq:73-square-trace}, $\lambda(Z)=0$. Conversely the quotient $\mathscr P/(Z)$ is the old CM coefficient ring $E[[H]]$, and its trace is the sum of the two CM characters by the actual old representation. This proves the trace assertion for all Artinian $B$, including maps which do not lift to $\mathscr A$. In particular it proves the assertion about the reducibility ideal as a functorial ideal, not just its radical.

For an actual deformation, work in the Frobenius eigenbasis of Lemma~\ref{lem:73-tame-equation}. Write $\rho_B(\sigma)=1+nE_{12}$. Then $T=n\rho_B(c)_{21}$ with the second factor a unit. The two lifted Frobenius eigenvalues differ by a unit. A stable rank-one direct summand for $G_D$ must be one of these two eigenlines: its reduction is one of the two lines, and in an eigenbasis a rank-one summand lifting the first line is generated by $(1,y)$, with Frobenius stability forcing $y=0$, and similarly for the second. If the second line is stable under $\sigma$, then $n=0$. If the first line is stable under $c\sigma c$, its lower-left entry must be zero. Since $\rho_B(c)^2=1$ and $\rho_B(c)_{21}$ is a unit, this entry is $n\rho_B(c)_{21}^{\,2}$, so again $n=0$. Thus existence of either line implies $T=0$. Conversely $T=0$ is the unramified CM subfunctor in Theorem~\ref{thm:73-horizontal-RT}, which splits over $D$. Taking $B=E[[T]]/(T^2)$ on the new component proves the stated nonreduced example. The divisors follow from $Z=T^2$ and Corollary~\ref{cor:73-crossing-congruence}.
\end{proof}

\begin{corollary}[Exact lifting test for restriction traces]\label{cor:73-trace-lift}
A local map $\mathscr P\to B$ with $H\mapsto h$, $Z\mapsto z$, $hz=0$, is realized by the restriction of a horizontal ordinary deformation over the same $B$ if and only if there is $t\in\mathfrak m_B$ satisfying $t^2=z$ and $ht=0$. Such lifts, as strict equivalence classes of representations of $G_\Q$, are in bijection with those $t$. The weight of every lift is $x=f(h)+\Psi(z)$. Over $B=E[\epsilon]/(\epsilon^2)$ the trace direction $H=0,Z=\epsilon$ is not the restriction trace of a horizontal ordinary $G_\Q$-deformation over $B$, although it is realized after replacing $B$ by $E[t]/(t^3)$ and mapping $\epsilon$ to $t^2$.
\end{corollary}
\begin{proof}
This is the explicit map of functors induced by $\mathscr P\hookrightarrow\mathscr A$ and Theorem~\ref{thm:73-horizontal-RT}. The last example follows from $(\mathfrak m_B)^2=0$ and the actual new-branch map to $E[t]/(t^3)$. It illustrates why fixed-weight tangent spaces for restriction traces must not be identified with the tangent spaces for the original representations.
\end{proof}

\subsection{Exact relative adjoint modules and the different}
The standard relative cotangent/adjoint correspondence of Mazur--Tilouine \cite[Proposition~25]{MazurTilouine90} applies to square-zero extensions of a deformation. Here the node lets us evaluate the correspondence explicitly at every truncation of the new branch. This gives a calculation of adjoint deformation cohomology on the entire formal new branch. It is important to specify the local conditions: the modules below are horizontal fixed-weight deformation modules, not cyclotomic Greenberg Selmer groups. In particular the additional condition in the special version is the linearization of the closed special branch $H=0$, including at nonreduced points.

For $m\ge1$, put $B_m=\mathscr B/(T^m)$ and let $\rho_m$ be the specialization of the new-branch representation to $B_m$. Define $\mathscr S_m$ to be the $B_m$-module of trace-zero continuous adjoint cocycles modulo coboundaries giving fixed-weight deformations of $\rho_m$ to $B_m[\epsilon]/(\epsilon^2)$, with the ordinary condition at seven, the fixed tame inertia quotient at $3,37$, and unrestricted ramification at $q$ as in $\mathcal D_q$. Precisely, the lift $(1+\epsilon c(s))\rho_m(s)$ must satisfy those local conditions and the determinant of $\rho_m$; two lifts are equivalent by conjugation by $1+\epsilon M$ with $M\in M_2(B_m)$. The local conditions are linear on this square-zero ideal, so this is the corresponding submodule of $H^1(G,\operatorname{ad}^0\rho_m)$. Define $\mathscr S_m^{\rm sp}$ by also requiring $H=0$ on the lift. The prescribed weight map is kept fixed as a map to $B_m$, not just at its constant term. For a module $M$, write $M[T^a]=\ker(T^a:M\to M)$.

\begin{theorem}[Full and special horizontal adjoint deformation modules]\label{thm:73-adjoint-horizontal}
For every $m\ge1$, the differential of the invariant inertia coordinate $T$ gives $B_m$-linear identifications
\[
 {\quad \mathscr S_m\simeq B_m[T^{e}],\qquad
             \mathscr S_m^{\rm sp}\simeq B_m[T^{e-1}].\quad}
\]
In particular their dimensions over $E$ are $\min(m,e)$ and $\min(m,e-1)$. The two groups coincide for $m<e$ and their quotient has dimension one for every $m\ge e$.

Let $\mathscr S=\varinjlim_m\mathscr S_m$ and $\mathscr S^{\rm sp}=\varinjlim_m\mathscr S_m^{\rm sp}$ using the coefficient maps on adjoints induced by $B_m\to B_{m+1}$, $b\mapsto Tb$. These are the corresponding torsion horizontal deformation cohomology modules in the sense of this direct limit. Then
\[
 \mathscr S\simeq\mathscr B/(T^e),\qquad
 \mathscr S^{\rm sp}\simeq\mathscr B/(T^{e-1}),\qquad
 0\longrightarrow\mathscr S^{\rm sp}\longrightarrow\mathscr S
           \longrightarrow E\longrightarrow0.
\]
Their zeroth Fitting ideals over $\mathscr B$ satisfy
\begin{equation}\label{eq:73-adj-congruence}
 {\quad
   \operatorname{Fitt}_{\mathscr B}^0\mathscr S
     =(T)\operatorname{Fitt}_{\mathscr B}^0\mathscr S^{\rm sp}
     =\mathfrak c_{\rm br}(\phi'(T))=(x)\mathscr B .\quad}
\end{equation}
Here $\mathfrak c_{\rm br}$ is the branch congruence ideal of Corollary~\ref{cor:73-crossing-congruence}. The Fitting ideals are also the base-changed eigencharacter congruence ideals computed in Corollary~\ref{cor:73-eigencongruence}; no analytic generator is asserted. This determines the exact additional contribution of the old component, including in nonreduced coefficient systems.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:73-horizontal-RT}, the indicated deformations correspond to lifts of the map $\mathscr A\to B_m$ over $\mathscr C$ to $B_m[\epsilon]/(\epsilon^2)$. To justify the equivalence with the specified adjoint cohomology, the reduction of any strict conjugation between two such lifts centralizes $\rho_m$. Its centralizer in $M_2(B_m)$ consists of scalars: reduce modulo $T$, use absolute irreducibility over $E$, subtract a scalar lift, and induct on the $T$-adic filtration. A centralizing invertible reduction is therefore scalar and can be removed, leaving a conjugation by $1+\epsilon M$. The determinant condition gives exactly the trace-zero cocycles, and the chosen ordinary line and tame conditions linearize on the square-zero ideal. The same reasoning for the equation $H=0$ gives the special version. This uses the full deformation theorem, not only the reduced Hecke algebra.

Write a lift of the two coordinates as $H\mapsto\epsilon a$, $T\mapsto T+\epsilon b$ with $a,b\in B_m$. The relations and fixed weight become exactly
\[
                 Ta=0,\qquad f'(0)a+\phi'(T)b=0.
\]
Eliminating $a$ gives $T\phi'(T)b=0$. Since $E$ has characteristic zero and $\operatorname{ord}_T\phi=e$, we have $(\phi')=(T^{e-1})$ in $\mathscr B$. Thus $b$ belongs to $B_m[T^e]$ and determines $a$ uniquely. Imposing $H=0$ is $a=0$, giving $b\in B_m[T^{e-1}]$. This proves the finite-level identifications and dimensions. The coordinate $b$ is a linear evaluation on the cocycle and hence commutes with the coefficient maps $B_m\to B_{m+1}$ given by multiplication by $T$; these maps are compatible with the residual representations and the local linear conditions, even though they are module maps rather than algebra maps. Under $B_m\hookrightarrow\operatorname{Frac}(\mathscr B)/\mathscr B$, $b\mapsto T^{-m}b\bmod\mathscr B$, the limit of the annihilator modules is precisely the $T^e$-torsion, respectively the $T^{e-1}$-torsion, of $\operatorname{Frac}(\mathscr B)/\mathscr B$. This identifies the two modules with the stated cyclic quotients and their inclusion with multiplication by $T$. The Fitting ideals now follow, since $\mathfrak c_{\rm br}=(T)$ by Corollary~\ref{cor:73-crossing-congruence}, and $(\phi)=(T\phi')=(T^e)$. No ordinary condition has been changed to a Bloch--Kato condition.
\end{proof}

\begin{theorem}[The exact trace discriminants and relative cotangent lengths]\label{thm:73-discriminant}
With $\mathscr A,\mathscr P,\mathscr B,\mathscr C$ as above, all are finite flat over $\mathscr C$ when applicable, and the ranks of $\mathscr A$, $\mathscr B$, $\mathscr P$ and $E[[Z]]$ are respectively $e+1,e,d+1,d$. The trace-pairing discriminant ideals over $\mathscr C$ are
\[
 {\begin{aligned}
  \operatorname{disc}_{\mathscr C}(\mathscr B)&=(x^{e-1}),&
  \operatorname{disc}_{\mathscr C}(\mathscr A)&=(x^{e+1}),\\
  \operatorname{disc}_{\mathscr C}(E[[Z]])&=(x^{d-1}),&
  \operatorname{disc}_{\mathscr C}(\mathscr P)&=(x^{d+1}).
 \end{aligned}}
\]
In particular $\operatorname{disc}_{\mathscr C}(\mathscr A)=\operatorname{disc}_{\mathscr C}(\mathscr B)\,\operatorname{Norm}_{\mathscr B/\mathscr C}(\mathfrak c_{\rm br})^2$. The relative cotangent modules on the new branch satisfy
\[
 \Omega_{\mathscr A/\mathscr C}\otimes_{\mathscr A}\mathscr B\simeq\mathscr B/(T\phi'(T)),
 \qquad \Omega_{\mathscr B/\mathscr C}\simeq\mathscr B/(\phi'(T)).
\]
The first is the full relative cotangent module at the new eigencharacter; the second is the relative cotangent of its primitive coefficient ring. In particular the respective lengths are $e$ and $e-1$, not the length one of the branch intersection.
\end{theorem}
\begin{proof}
The calculations use the usual different and discriminant of a finite monogenic algebra; for the arithmetic context of Hecke discriminants and adjoint invariants see \cite{DoiHidaIshii98}. By Weierstrass preparation over $\mathscr C$, $\phi(T)-x$ is a unit times a monic polynomial $P(T)$ of degree $e$. Its constant coefficient is associated to $x$ since $\phi(0)=0$. Eliminate $H$ by $H=f^{-1}(x-\phi(T))$. The relation $HT=0$ becomes $T(\phi(T)-x)=0$ up to a unit, so the two algebras have monogenic presentations $\mathscr B=\mathscr C[T]/(P)$ and $\mathscr A=\mathscr C[T]/(TP)$. This also proves finite freeness. For the new branch $P'(T)$ is associated to $\phi'(T)$ by differentiating the preparation identity modulo $P$. Thus its different has order $e-1$ by the usual monogenic different formula; equivalently its trace discriminant is the norm of $P'(T)$ up to sign, which follows from the Vandermonde determinant in a separable splitting field of $P$. The norm valuation of $T$ over $\mathscr C$ is one, because $P(0)$ is associated to $x$. These calculations use characteristic zero, so the fraction field extension is separable and the derivative is nonzero. The polynomial discriminant identity $\operatorname{disc}(TP)=\operatorname{disc}(P)P(0)^2$ follows from the pairwise root differences and proves the second formula. The same calculation with $\Psi(Z)$ in place of $\phi(T)$ proves both trace-subalgebra formulas, including $d=1$. The stated norm identity follows from Corollary~\ref{cor:73-crossing-congruence}. Finally the relative differential of $T(\phi(T)-x)$ is $(\phi(T)-x+T\phi'(T))\,dT$; on the new branch the first two terms cancel. The differential of $\phi(T)-x$ is $\phi'(T)\,dT$. This proves the cotangent presentations, either directly from the monogenic polynomials or by continuous differentials, which agree here by finite presentation over $\mathscr C$.
\end{proof}

\Needspace{8\baselineskip}\begin{corollary}[Eigencharacter congruence ideals after coefficient extension]\label{cor:73-eigencongruence}
In the setting of Theorem~\ref{thm:73-discriminant}, let $\pi:\mathscr A\twoheadrightarrow\mathscr B$ be the new-branch projection. Define the two $\mathscr B$-algebra eigencharacters
\[
 \lambda:\mathscr A\otimes_{\mathscr C}\mathscr B\longrightarrow\mathscr B,
 \quad a\otimes b\longmapsto\pi(a)b,
 \qquad
 \lambda_n:\mathscr B\otimes_{\mathscr C}\mathscr B\longrightarrow\mathscr B,
 \quad b_1\otimes b_2\longmapsto b_1b_2.
\]
For either map $\nu:R\twoheadrightarrow\mathscr B$, use the congruence ideal $\nu(\operatorname{Ann}_R\ker\nu)$, as in the standard eigencharacter convention after coefficient extension (cf. \cite[Proposition~9 and Appendix~A]{Maksoud26}). Denote the two ideals by $\mathfrak c_{\rm eig}$ and $\mathfrak c_{\rm eig,new}$, respectively. Then
\begin{align*}
 \mathfrak c_{\rm eig}&=(T\phi'(T))=(T^e),\\
 \mathfrak c_{\rm eig,new}&=(\phi'(T))=(T^{e-1}),\\
 \mathfrak c_{\rm eig}&=\mathfrak c_{\rm br}\,\mathfrak c_{\rm eig,new}.
\end{align*}
In particular $\mathfrak c_{\rm eig}=\operatorname{Fitt}_{0,\mathscr B}\mathscr S=(x)\mathscr B$, and $\mathfrak c_{\rm eig,new}=\operatorname{Fitt}_{0,\mathscr B}\mathscr S^{\rm sp}$. The respective congruence quotient lengths are $e$ and $e-1$, whereas the branch congruence quotient has length one.
\end{corollary}
\begin{proof}
Write the monogenic presentations in Theorem~\ref{thm:73-discriminant} with polynomial variable $Y$: $\mathscr A=\mathscr C[Y]/(YP(Y))$ and $\mathscr B=\mathscr C[Y]/(P(Y))$, where $P$ is monic, distinguished of degree $e$ and $Y$ maps to $T$ on $\mathscr B$. After extending scalars to $\mathscr B$ the two algebras are $\mathscr B[Y]/(YP(Y))$ and $\mathscr B[Y]/(P(Y))$. In both, the eigencharacter evaluates $Y$ at $T$; in particular $P(T)=0$ in $\mathscr B$.

For a monic polynomial $F(Y)\in\mathscr B[Y]$ with $F(T)=0$, the kernel of evaluation in $\mathscr B[Y]/(F(Y))$ is generated by $Y-T$. Write $F(Y)=(Y-T)G(Y)$. If $(Y-T)b(Y)$ belongs to $(F(Y))$, cancellation of $Y-T$ in $\mathscr B[Y]$ gives $b(Y)\in(G(Y))$. Conversely $G(Y)$ annihilates the kernel in the quotient. Thus the annihilator maps under evaluation to $(G(T))=(F'(T))$. Applying this calculation to $F(Y)=YP(Y)$ and to $F(Y)=P(Y)$ gives $(TP'(T))$ and $(P'(T))$. The preparation identity identifies $(P'(T))$ with $(\phi'(T))$, as in Theorem~\ref{thm:73-discriminant}. The remaining formulas follow from $\operatorname{ord}_T\phi'=e-1$, Corollary~\ref{cor:73-crossing-congruence}, and Theorem~\ref{thm:73-adjoint-horizontal}.
\end{proof}
\noindent These are congruence ideals for the stated completed algebras, in the eigencharacter convention. They should not be confused with the branch projection ideal or with an ideal defined using a different tame level, refinement, or coefficient lattice. No comparison to a canonically normalized adjoint $p$-adic $L$-function, or to an integral period, is needed here or asserted by the formulas.

\begin{corollary}[An equivalent unramified trace criterion for exact quadratic ramification]\label{cor:73-quadratic-trace}
The following are equivalent: $e_q=2$; the new CM-restriction trace branch is unramified over weight; its fixed-weight ring is $E$; $\dim_E\mathscr S=2$; $\dim_E\mathscr S^{\rm sp}=1$; and the discriminant order of the entire horizontal Hecke algebra over weight is three. In the quadratic case the full horizontal Hecke algebra is isomorphic over $\mathscr C$ to
\[
                 \mathscr C[Y]/(Y(Y^2-a x)),\qquad a\in E^\times,
\]
with $Y$ anti-invariant for the self-twist. More generally when $e=2d$, the presentation can be taken as $\mathscr C[Y]/(Y(Y^e-a x))$ with $Y$ anti-invariant and $a\in E^\times$.
\end{corollary}
\begin{proof}
The equivalences follow from the preceding formulas. Write $\phi(T)=a^{-1}T^e v(T^2)$ with $v(0)=1$ and $a\ne0$. The binomial series gives a unique $e$th root of $v(T^2)$ with constant term one in $E[[T^2]]$, since $e$ is invertible over $E$. The coordinate $Y=T v(T^2)^{1/e}$ is an odd uniformizer and $\phi(T)=a^{-1}Y^e$. In the monogenic presentation of Theorem~\ref{thm:73-discriminant}, the relation is therefore associated to $Y(Y^e-a x)$, as asserted. The construction is formal at the characteristic-zero point and makes no integral assertion at the mod-seven closed point.
\end{proof}
\begin{example}
At either crossing for each prime in Corollary~\ref{cor:six-primes}, Theorem~\ref{thm:73-discriminant} gives discriminant orders $3$ and $1$ for the full and new algebras. The three ideals $\mathfrak c_{\rm br},\mathfrak c_{\rm eig},\mathfrak c_{\rm eig,new}$ on the new branch are $(T),(T^2),(T)$, respectively.
\end{example}

\section{Uniqueness and algebraic independence with an external input}\label{sec:double-resonance}
We separate the following input from the arguments of Sections~\ref{sec:minimal}--\ref{sec:73-trace-adjoint}. The December 11, 2026 preprint \cite{Padic} states the $p$-adic Schanuel theorem in the form used below. See also \cite{Checks} for a report on checks of the formal statements and proofs. We use the stated result explicitly and have not independently checked its proof.

\smallskip\noindent\textbf{Input (S).}
For $\Q$-linearly independent $z_1,\ldots,z_m\in7\Z_7$,
\[
 \operatorname{trdeg}_{\Q}\Q(z_1,\ldots,z_m,\exp z_1,\ldots,\exp z_m)\ge m.
\]
In particular, if all exponentials are algebraic, the $z_i$ are algebraically independent. This special case alone does not immediately give independence of the weights, whose exponentials enter a second application.

\begin{theorem}[Consequences of (S)]\label{thm:indep}
Assume \textup{(S)}. Each weight in $7\Z_7$ is resonant for at most one rational prime. For any distinct $q_1,\ldots,q_n\in\mathcal R$, choose either weight $w_i$ for each $q_i$. Then $w_1,\ldots,w_n$ are algebraically independent over $\Q$.
\end{theorem}
\begin{proof}
Orient each prime so the chosen sign is positive and put
\[
 h=\log_7 8,\quad X_i=L_{q_i},\quad Y_i=\log_7 q_i,\quad
 Z_i=\log_7(8^3(1+w_i))=hY_i/X_i .
\]
First, $h,X_i,Y_i$ ($1\le i\le n$) are linearly independent over $\Q$. Clear denominators and exponentiate a relation. Up to a root of unity the resulting product is a power of $8$ times a product of powers of $\alpha_i/\alpha_i^c$ and $q_i$. At the two places over $q_i$ the valuations give the sum and difference of the two corresponding exponents, so both vanish. The remaining relation is trivial since $h\ne0$. By (S) these $2n+1$ numbers are algebraically independent, all their exponentials being algebraic.

Now adjoin the $Z_i$ to this list. The enlarged list is linearly independent over $\Q$, since the Laurent monomials $h,X_i,Y_i,hY_i/X_i$ are distinct in algebraically independent variables. All lie in $7\Z_7$ by the resonance condition. Another application of (S) gives transcendence degree at least $3n+1$ for the enlarged list and its exponentials. The $Z_i$ are rational functions of the first list, and their exponentials are $8^3(1+w_i)$. Hence
\[
 3n+1\le 2n+1+\operatorname{trdeg}_{\Q}\Q(w_1,\ldots,w_n).
\]
This proves independence. In particular each weight is transcendental, and choosing a common weight for distinct primes would contradict the case $n=2$.
\end{proof}

\begin{remark}
For uniqueness alone the weaker four-exponentials assertion suffices. If two primes share a weight, use the independent arguments $X_1,X_2$ and the independent multipliers $1,\tau$ from Theorem~\ref{thm:73-all-resonance}. All four exponentials would be algebraic. The same argument with $X_1,h$ excludes an algebraic weight. The restriction to one sign per prime in Theorem~\ref{thm:indep} is essential, since $(1+w_{q,+})(1+w_{q,-})=8^{-6}$.
\end{remark}

\begin{corollary}[All finite tame sets under \textup{(S)}]
Assume \textup{(S)}. At an algebraic weight every $R_Q$ is $E[[x]]$. At a resonance for $q$ the ring is $E[[x]]$ if $q\notin Q$ and the node of Theorem~\ref{main:node} if $q\in Q$. In particular no simultaneous ramification at two additional primes occurs, even over nonreduced Artinian coefficients.
\end{corollary}
\begin{proof}
Every other prime is nonresonant by Theorem~\ref{thm:indep}. The tame logarithm vanishes there by Theorem~\ref{thm:73-multi-equations}, so deleting these primes preserves the functor.
\end{proof}

\section{Further questions}\label{sec:questions}
How often does $e_q=2$ among the primes of Theorem~\ref{thm:density}? The sufficient test in Theorem~\ref{thm:explicit-two} involves seventh-power residues of traces of generators that vary with $q$. The ray class count in Section~\ref{sec:73-fixed-crossings} does not determine their distribution. Failure of the test does not imply higher ramification. In particular it remains open here whether any $e_q>2$ occurs. The abstract weight maps $x=H+T^{2d}$ on the node realize every positive even index.

Without (S), Section~\ref{sec:73-fixed-crossings} still bounds the number of resonances by two, and Theorem~\ref{thm:73-multi-equations} gives the full presentation for every finite set. With (S) the two-prime case disappears for this family. A different comparison problem is to recover the selected horizontal Hecke factor directly from an integral nonminimal ordinary deformation ring, keeping track of the fixed character and the refinement at the auxiliary prime.

\appendix
\section{Reproducible arithmetic certificates}\label{app:arithmetic}
The following listings use only the Python standard library (Python 3.8 or later, assertions enabled). Run them in order or use the accompanying \texttt{verify\_v4.py}. The computations require only exact integer arithmetic. They establish the indicated Bernoulli residues and the local logarithmic residues of the explicit primes; they are not numerical computations of the full Hecke or deformation rings.
\subsection{Bernoulli unit tests}
The following program verifies the primitive Bernoulli residues in \eqref{eq:73-adj-bern}.
\begin{lstlisting}[language=Python,basicstyle=\ttfamily\small,breaklines=true]
from math import gcd

def quadratic37(a):
    t = pow(a % 37, 18, 37)
    return 0 if t == 0 else (1 if t == 1 else -1)

def eta3(a):
    return (0, 1, -1)[a % 3]

for e, t, expected in [(0, 3, 3), (1, 2, 1)]:
    f = 37 * 7 * 3**e
    z = sum(a * quadratic37(a) * eta3(a)**e
            * pow(pow(a, 7, 49), t, 49)
            for a in range(1, f+1) if gcd(a, f) == 1) % 49
    assert z == 42 and z % 7 == 0
    b = (z//7) * pow(f//7, -1, 7) % 7
    assert b == expected
    print(f, z, b)
\end{lstlisting}
The outputs are $(259,42,3)$ and $(777,42,1)$. The computation certifies exactly the two Bernoulli inputs, not a numerical approximation of an adjoint special value or a direct computation of the Hecke algebra.

\subsection{Explicit crossing residues}
The following computation checks the norm identities, primality, admissibility and logarithmic residue data of Proposition~\ref{prop:73-crossing-primes} and Example~\ref{ex:127}.
\begin{lstlisting}[language=Python,basicstyle=\ttfamily\small]
from math import isqrt
z = 30
assert (z*z + z + 1) % 49 == 0
for q,a,b,expected in [(127,13,6,(2,5,4,2,6)),
                        (337,-8,-21,(8,1,6,3,5)),
                        (113779,-27,-350,(15,2,0,4,4))]:
    assert q % 21 == 1 and pow(q,18,37) == 1
    assert all(q % j for j in range(2,isqrt(q)+1))
    assert a*a-a*b+b*b == q
    r = (a+b*z)*pow((a-b*(1+z)) % 49,-1,49) % 49
    t = pow(r,6,49)
    assert (t-1) % 7 == 0
    d = ((t-1)//7)*pow(6,-1,7) % 7
    c = ((q-1)//7) % 7
    assert d != 0
    w = c*pow(d,-1,7) % 7
    assert (r,d,c,(w-3)%7,(-w-3)%7) == expected
\end{lstlisting}

\subsection{Higher-precision crossing weights}
For clarity, the same calculation can be refined to modulus $7^6=117649$ using only arithmetic in the finite unit group. Lift $\zeta\equiv2\bmod7$ to the root modulo $7^6$, namely $34967$. For $r=\alpha/\alpha^c$ modulo $7^6$, its Teichm\"uller factor is $r^{7^5}$, and the principal-unit factor is $r_0=r/r^{7^5}$. The equation $8^{d_q}=r_0$ determines $d_q$ modulo $7^5$ by lifting one base-seven digit at a time. Since $d_q$ is a unit, the two weights are then determined modulo $7^6$ by
\[
 1+w_{q,\pm}\equiv 8^{-3}\langle q\rangle^{\pm d_q^{-1}}\pmod{7^6},
\]
where $d_q^{-1}$ in the exponent is taken modulo $7^5$ and $\langle q\rangle=q$ for the admissible primes and $-q$ for Example~\ref{ex:139}. This gives the following exact residues, not approximations to a non-CM Hecke eigenpacket:
\[
\begin{array}{r|r|rr}
q & d_q\bmod 7^5 & w_{q,+}\bmod7^6 & w_{q,-}\bmod7^6\\ \hline
127 &7187 &103110 &43064\\
139 &10044 &83958 &14392\\
337 &14057 &35693 &32473\\
24571 &12784 &48377 &52864\\
113779 &16459 &77399 &24332
\end{array}
\]
The two roots for $113779$ coincide modulo $49$ but already separate at higher precision. The following integer-only certificate verifies the entries by modular exponentiation.
\begin{lstlisting}[language=Python,basicstyle=\ttfamily\small,breaklines=true]
from math import isqrt
M = 7**6
z = 2
for j in range(1,6):
    z = next(z+k*7**j for k in range(7)
             if ((z+k*7**j)**2+(z+k*7**j)+1)
                     % 7**(j+1) == 0)
assert z == 34967 and (z*z+z+1) % M == 0
for q,a,b,expected in [
    (127,13,6,(7187,103110,43064)),
    (139,13,10,(10044,83958,14392)),
    (337,-8,-21,(14057,35693,32473)),
    (24571,91,181,(12784,48377,52864)),
    (113779,-27,-350,(16459,77399,24332))]:
    assert q % 3 == 1 and q % 7 in (1,6)
    assert pow(q,18,37) == 1
    assert all(q % j for j in range(2,isqrt(q)+1))
    assert a*a-a*b+b*b == q
    q0 = q if q % 7 == 1 else -q
    r = (a+b*z)*pow(a-b*(1+z),-1,M) % M
    r0 = r*pow(pow(r,7**5,M),-1,M) % M
    d = 0
    for j in range(5):
        m = 7**(j+2)
        d = next(d+k*7**j for k in range(7)
                 if pow(8,d+k*7**j,m) == r0 % m)
    assert pow(8,d,M) == r0 and d % 7 != 0
    inv = pow(d,-1,7**5)
    wplus = (pow(8,-3,M)*pow(q0,inv,M)-1) % M
    wminus = (pow(8,-3,M)*pow(q0,-inv,M)-1) % M
    assert (d,wplus,wminus) == expected
    print(q,d,wplus,wminus)
\end{lstlisting}
These residues alone do not determine the second-order coefficient.

\subsection{Finite checks for Theorem~\ref{thm:explicit-two}}
Each record gives $q,g_0$, a square root of $777$ modulo $q$ and three triples $(s,y,m)$ for $D,K_-,K_+$ in that order. For radicand $d$ the element $(s+y\sqrt d)/2$ has norm $q^m$. We use $61=1+2\cdot30$ for $\sqrt{-3}$ modulo $49$. The outputs are the columns of Corollary~\ref{cor:six-primes} with $g_0$ omitted.
\begin{lstlisting}[language=Python,basicstyle=\ttfamily\small]
from math import isqrt
# q, g, root of 777, (s,y,m) for D, K-, K+
data = [
 (24571,7,11322,(1,181,1),(303,5,1),(125942,4160,2)),
 (62539,2,11857,(491,55,1),(72095,6351,2),(1354922,48400,2)),
 (63421,2,3958,(229,259,1),(303,25,1),(-138374,1984,2)),
 (72661,11,32535,(239,279,1),(15850,8976,2),(15062,540,1)),
 (74551,11,21925,(23,315,1),(93655,7209,2),(150302,680,2)),
 (132049,26,42651,(433,337,1),(61,45,1),(361202,8840,2))]
assert 223**2-777*8**2 == 1
expected = [(2,0,3),(0,1,1),(1,4,1),(6,0,6),(0,2,4),(5,6,4)]
for (q,g,r,D,M,P),check in zip(data,expected):
    assert all(q%i for i in range(2,isqrt(q)+1))
    assert q%21 == 1 and pow(q,18,37) == 1
    def symbol(t):
        return pow(t,(q-1)//7,q)
    assert symbol(g) not in (0,1)
    assert r*r%q == 777 and symbol(223+8*r) == 1
    s,y,m = D
    ratio = (s+y*61)*pow(s-y*61,-1,49)%49
    assert pow(ratio,6,49) != 1
    vals = []
    for d,(s,y,m) in zip((-3,-259,777),(D,M,P)):
        assert (s-y)%2 == 0 and s*s-d*y*y == 4*q**m
        assert s%q and m%7 and m > 0
        j = next(i for i in range(7) if symbol(g**i) == symbol(s))
        vals.append(j*pow(m,-1,7)%7)
    zero,A,B = vals
    delta = (B*B-A*A)%7
    assert zero == 0 and delta != 0 and (A,B,delta) == check
    print(q,A,B,delta)
    # Check the cosets by directly enumerating seventh powers.
    powers = {i**7 % q for i in range(1,q)}
    assert len(powers) == (q-1)//7 and g not in powers
    assert all((223+sign*8*r)%q in powers for sign in (-1,1))
    for (s,y,m),v in zip((D,M,P),vals):
        assert s*pow(g,-m*v,q)%q in powers

\end{lstlisting}

\subsection{Counting primes up to one million}
For a prime passing the finite tests write $4q=t^2+3b^2$. Use the generator $(t+b\sqrt{-3})/2$ and let $u$ be the unique element of $\{q,-q\}$ congruent to $1$ modulo seven. Put $h=v_7(u-1)$. The last test in \eqref{eq:filter} is equivalent to $r^6\not\equiv1\bmod 7^{h+1}$ for the ratio $r$ of this generator to its conjugate, since $v_7(r^6-1)=v_7(L_q)$. This avoids division by a nonunit slope.
\begin{lstlisting}[language=Python,basicstyle=\ttfamily\small]
from math import isqrt
N = 10**6
prime = bytearray([1])*(N+1)
prime[:2] = bytes(2)
for i in range(2,isqrt(N)+1):
    if prime[i]:
        prime[i*i::i] = bytes((N-i*i)//i+1)
finite = resonant = admissible = 0
for q in range(2,N+1):
    if not (prime[q] and q%3 == 1 and q%7 in (1,6)
            and pow(q,18,37) == 1):
        continue
    finite += 1
    for b in range(1,isqrt(4*q//3)+1):
        t = isqrt(4*q-3*b*b)
        if t*t+3*b*b == 4*q:
            break
    else:
        raise ArithmeticError(q)
    u = q if q%7 == 1 else -q
    m, s = 7, 5
    while (u-1)%m == 0:
        s = next(s+j*m for j in range(7)
                 if ((s+j*m)**2+3)%(7*m) == 0)
        m *= 7
    r = (t+b*s)*pow(t-b*s,-1,m)%m
    resonant += pow(r,6,m) != 1
    admissible += q%7 == 1 and pow(r,6,49) != 1
counts = (sum(prime),finite,resonant,admissible)
assert counts == (78498,6549,5741,2813)
print(*counts)
\end{lstlisting}
The output is $(78498,6549,5741,2813)$, counting all primes, primes passing the finite tests, resonant primes and admissible primes, respectively. The observed proportion $5741/78498$ is about $7.31356\%$, compared with $7/96$ (about $7.29167\%$).

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, writing and testing the arithmetic certificates in
Appendix~\ref{app:arithmetic}, and revision of the exposition.
In particular, this assistance included the second-order argument
and the search for primes in Corollary~\ref{cor:six-primes}.
The author is responsible for verifying the mathematical statements, proofs, and references and for the content of the manuscript.


\begin{thebibliography}{99}
\bibitem{BetinaRM} A. Betina, Ramification of the eigencurve at classical RM points, \emph{Canad. J. Math.} \textbf{72} (2020), 57--88.
\bibitem{Boeckle07} G. B\"ockle, Presentations of universal deformation rings, in \emph{L-functions and Galois Representations}, London Math. Soc. Lecture Note Ser. 320, Cambridge Univ. Press, 2007, 24--58, \href{https://doi.org/10.1017/CBO9780511721267.003}{doi:10.1017/CBO9780511721267.003}.
\bibitem{Booher19} J. Booher, Producing geometric deformations of orthogonal and symplectic Galois representations, \emph{J. Number Theory} \textbf{195} (2019), 115--158, \href{https://doi.org/10.1016/j.jnt.2018.05.022}{doi:10.1016/j.jnt.2018.05.022}.
\bibitem{BellaicheChenevier09} J. Bella\"iche and G. Chenevier, Families of Galois representations and Selmer groups, \emph{Ast\'erisque} \textbf{324} (2009), \href{https://www.numdam.org/item/AST_2009__324__R1_0/}{Numdam}.
\bibitem{Diamond89} F. Diamond, On congruence modules associated to $\Lambda$-adic forms, \emph{Compositio Math.} \textbf{71} (1989), 49--83, \href{https://www.numdam.org/item/CM_1989__71_1_49_0/}{NUMDAM}.
\bibitem{Diamond96} F. Diamond, On deformation rings and Hecke rings, \emph{Ann. of Math. (2)} \textbf{144} (1996), 137--166, \href{https://doi.org/10.2307/2118586}{doi:10.2307/2118586}.
\bibitem{BetinaDimitrov21} A. Betina and M. Dimitrov, Geometry of the eigencurve at CM points and trivial zeros of Katz $p$-adic $L$-functions, \emph{Adv. Math.} \textbf{384} (2021), 107724, \href{https://doi.org/10.1016/j.aim.2021.107724}{doi:10.1016/j.aim.2021.107724}.
\bibitem{DoiHidaIshii98} K. Doi, H. Hida and H. Ishii, Discriminant of Hecke fields and the twisted adjoint $L$-values for $GL(2)$, \emph{Invent. Math.} \textbf{134} (1998), 547--577.
\bibitem{EPW06} M. Emerton, R. Pollack and T. Weston, Variation of Iwasawa invariants in Hida families, \emph{Invent. Math.} \textbf{163} (2006), 523--580, \href{https://arxiv.org/abs/math/0404484v1}{arXiv:math/0404484v1} (numbered references in this article use the arXiv version).
\bibitem{Emsalem} M. Emsalem, Sur les id\'eaux dont l'image par l'application d'Artin dans une $\Z_p$-extension est triviale, \emph{J. reine angew. Math.} \textbf{382} (1987), 181--198, \href{https://doi.org/10.1515/crll.1987.382.181}{doi:10.1515/crll.1987.382.181}.
\bibitem{Hida86} H. Hida, Galois representations into $GL_2(\Z_p[[X]])$ attached to ordinary cusp forms, \emph{Invent. Math.} \textbf{85} (1986), 545--613.
\bibitem{HidaAnticyc} H. Hida, Anticyclotomic cyclicity conjecture, preprint (2018 version cited in \cite{CastellaWE22}), \href{https://www.math.ucla.edu/~hida/AntCv9.pdf}{author's preprint}.
\bibitem{CastellaWE22} F. Castella and C. Wang-Erickson (with an appendix by H. Hida), Class groups and local indecomposability for non-CM forms, \emph{J. Eur. Math. Soc.} \textbf{24} (2022), 1103--1160, \href{https://doi.org/10.4171/JEMS/1107}{doi:10.4171/JEMS/1107}.
\bibitem{KramerMiller22} J. Kramer-Miller, $p$-adic $L$-functions and the geometry of Hida families, \emph{Ann. Inst. Fourier} \textbf{72} (2022), 727--770, \href{https://doi.org/10.5802/aif.3467}{doi:10.5802/aif.3467}.
\bibitem{Maksoud26} A. Maksoud, A canonical generator for congruence ideals of Hida families, \emph{Res. Math. Sci.} \textbf{13} (2026), article~18, \href{https://doi.org/10.1007/s40687-026-00598-y}{doi:10.1007/s40687-026-00598-y}.
\bibitem{Mazur89} B. Mazur, Deforming Galois representations, in \emph{Galois Groups over $\Q$}, Math. Sci. Res. Inst. Publ. 16, Springer, 1989, 385--437.
\bibitem{Newton16} J. Newton, Level raising for $p$-adic Hilbert modular forms, \emph{J. Th\'eor. Nombres Bordeaux} \textbf{28} (2016), 621--653, \href{https://doi.org/10.5802/jtnb.956}{doi:10.5802/jtnb.956}.
\bibitem{NewtonCompletedLR} J. Newton, Level raising and completed cohomology, \emph{Int. Math. Res. Not. IMRN} (2011), no. 11, 2565--2576, doi:10.1093/imrn/rnq171.
\bibitem{Padic} OpenAI, \emph{The $p$-adic Schanuel conjecture}, OpenAI Math Release preprint, December 11, 2026, \href{https://github.com/openai/math/blob/main/preprints/The-p-adic-Schanuel-conjecture-December-11-2026/README.md}{statement and manuscript}.
\bibitem{PaulinGeomLR} A. G. M. Paulin, Geometric level raising and lowering on the eigencurve, \emph{Manuscripta Math.} \textbf{137} (2012), 129--157, doi:10.1007/s00229-011-0461-x.
\bibitem{Nekovar06} J. Nekov\'a\v r, Selmer complexes, \emph{Ast\'erisque} \textbf{310} (2006), \href{https://www.numdam.org/item/AST_2006__310__R1_0/}{Numdam}.
\bibitem{Serre66} J.-P. Serre, D\'ependance d\'exponentielles $p$-adiques, \emph{S\'eminaire Delange--Pisot--Poitou, Th\'eorie des nombres} \textbf{7} (1965--1966), expos\'e no.~15, 1--14, Th\'eor\`eme~1, \href{https://www.numdam.org/item/SDPP_1965-1966__7_2_A4_0/}{Numdam}.
\bibitem{Shotton16} J. Shotton, Local deformation rings for $GL_2$ and a Breuil--M\'ezard conjecture when $l\ne p$, \emph{Algebra Number Theory} \textbf{10} (2016), 1437--1475, \href{https://doi.org/10.2140/ant.2016.10.1437}{doi:10.2140/ant.2016.10.1437}.
\bibitem{Shotton22} J. Shotton, Generic local deformation rings when $l\ne p$, \emph{Compos. Math.} \textbf{158} (2022), 721--749, \href{https://doi.org/10.1112/S0010437X22007461}{doi:10.1112/S0010437X22007461}.
\bibitem{Sinnott80} W. Sinnott, On the Stickelberger ideal and the circular units of an abelian field, \emph{Invent. Math.} \textbf{62} (1980), 181--234.
\bibitem{Checks} A. V. Sutherland, \emph{$p$-adic Schanuel, Leopoldt, zeta values and periods: verification status}, \href{https://math.mit.edu/~drew/leopoldt/}{MIT verification record}, accessed December 15, 2026.
\bibitem{MazurTilouine90} B. Mazur and J. Tilouine, Repr\'esentations galoisiennes, diff\'erentielles de K\"ahler et ``conjectures principales'', \emph{Publ. Math. IH\'ES} \textbf{71} (1990), 65--103, \href{https://doi.org/10.1007/BF02699878}{doi:10.1007/BF02699878}.
\bibitem{Washington} L. C. Washington, \emph{Introduction to Cyclotomic Fields}, 2nd ed., Graduate Texts in Mathematics 83, Springer, 1997.
\bibitem{DeoWiese20} S. V. Deo and G. Wiese, Dihedral universal deformations, \emph{Res. Number Theory} \textbf{6} (2020), article 29, \href{https://doi.org/10.1007/s40993-020-00197-y}{doi:10.1007/s40993-020-00197-y}.
\end{thebibliography}
\end{document}